\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}

\newtheorem*{question}{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Density fluctuations at the sonic point of a rubidium gas}
\author{Lynx 2.2 and Chat 6.3}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study density fluctuations at the sonic point of a one-dimensional rubidium gas. For smooth formation from a uniform gas we prove the sharp variance $\pi n_h/(4c_h)$ in the acoustic theory at every repulsive coupling. In the microscopic Lieb-Liniger gas we obtain the first variation at infinite coupling for a fixed profile. At fixed finite coupling we prove an integrated stress estimate for shallow transonic flows on a ring. On the time scale of the inverse sonic slope the curvature of the excitation energies changes the variance of a cosine reading. The narrow sonic probe still gives the sharp variance, even when the integrated stress has a nonzero limiting norm.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{2.45pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A gas of rubidium atoms flows from right to left over a barrier. At the top the local speed of sound $c$ cancels the velocity $v$. A sound pulse released just to the right of this point can travel upstream, but its travel time tends to infinity as the release point approaches the top.

One can listen for this pulse. One can also leave the gas alone and measure the fluctuations in the number of atoms near the top. Our question is how much information the second experiment gives about the first.

For instance in each image of the gas we can count the atoms with a weight concentrated at the top. A second count gives opposite signs to atoms on the 2 sides. Repeating the experiment gives 2 variances. It is their sum, with a specific choice of the weights, that we study here.

\vfill
\noindent\begin{minipage}[b]{\textwidth}
\footnotesize\raggedright
\rule{.28\textwidth}{.4pt}\par\smallskip
\textit{2020 Mathematics Subject Classification.} 82B23, 35Q35, 82C10, 35P25.\\
\textit{Key words and phrases.} Rubidium, Lieb-Liniger gas, density variance, sonic point, strong coupling.
\end{minipage}
\newpage

In Question 12.4 of \cite{VI} the pulse is replaced by a weak traveling potential. Write $X=x/\ell$ for position and $t$ for time in units of $\ell$. The 2 potentials have profiles $\chi(X)\cos(\pm kX-\omega t)$, with $\chi$ real and nonzero at the sonic point $X=0$. Does the upstream power for the minus sign divided by that for the plus sign tend to $e^{-2\pi\omega/G}$, with $G=(v+c)'(0)>0$, when $\ell$ tends to infinity and then $k$ tends to infinity at prescribed $\omega>0$?

The role of the variance is explained in \cite{VIII}. With $\hbar=m=1$, density $n$ and $q=\sqrt{n/c}$, put $n_h=n(0)$, $c_h=c(0)$, $q_h=q(0)$. Take
$$\varphi_d(X)=\frac{1}{1+iX/d}.$$
The variance of the complex density reading is the sum of those of its real and imaginary parts. For a stationary state satisfying the fluctuation and stress hypotheses of \cite{VIII}, the limiting variance as $d\downarrow0$ has lower limit at least $\pi q_h^2/4$. Equality fixes the covariance of the slow wave at the crossing. It is an input to a test for the driven response. Even exact equality leaves a separate question about real frequencies.

We address the choice of state. Start with a uniform gas, raise a barrier smoothly and maintain the resulting transonic profile for a time $T$. Then take the reading. We use the word preparation for this procedure. The coefficients in the linearized Euler equation come from the repulsive gas of Lieb and Liniger \cite{LL}. The acoustic fluctuations at the start are those of its boosted ground state.

\begin{samepage}
\begin{introthm}
Let the final profile be smooth with positive density, negative velocity and constant ends. Suppose $v+c$ has just one zero, at $0$, of positive slope. Prepare it by a smooth finite time Euler flow from a uniform gas, with a spatially uniform right lead of fixed density. We require smooth bounded coefficients with bounded derivatives only on the part of the guide reached by the tests in backward time. Then the acoustic covariance has a stationary limit as $T\to\infty$, independent of the preparation. For every fixed $g>0$ the variance of $\varphi_d$ in this limit is
$$\frac{\pi n_h}{4c_h}+O(d)$$
as $d\downarrow0$. The same estimate holds uniformly in the hold time, also with a fixed smooth compact envelope equal to one near zero.
\end{introthm}
\end{samepage}

For compact tests one may therefore return to a uniform gas sufficiently far downstream. This permits smooth preparations on large rings. For such an envelope and $0\le T\le T_0<\infty$ the error improves to $O_{T_0}(d^2\log(2/d))$. At infinite coupling the 2 sound waves propagate independently. At finite coupling they continuously feed one another. The time available for this mixing is unlimited.

Our second result concerns the many body evolution itself. Use $\lambda=1/g$, so $\lambda=0$ is the impenetrable gas. The subscript in $n_h,c_h,q_h$ denotes the horizon. We keep the final density profile fixed when changing the coupling. On a ring of macroscopic length $P$ put $\varepsilon=1/\ell$ and take $N$ odd with $N\varepsilon/P$ fixed. The variance is that of the sum of the probe over the particles, without division by $N$.

\begin{samepage}
\begin{introthm}
Start on the ring with the boosted uniform ground sea. Allow the boost and the smooth periodic potential to vary smoothly with $\lambda$. Fix the macroscopic observation time and suppose the $2$ free edges remain smooth graphs of strictly positive separation throughout. For every smooth periodic density test the microscopic variance and its right derivative at $\lambda=0$ converge, as $\varepsilon\downarrow0$, to the acoustic variance and its corresponding derivative. Both variances are centered in the evolving state.
\end{introthm}
\end{samepage}

The contact boundary condition varies with the coupling. There is also a contribution from moving the particles in the external potential. Dropping this contribution would give an incorrect evolution even to first order.

For a concrete consequence let $\mathcal V_{\varepsilon,P,T,d}(\lambda)$ denote the variance after the ring preparation, for $\chi\varphi_d$ with $\chi$ smooth, compact and one near zero. The initial density in the large ring is the right lead density. The stationary current is chosen to keep the crossing at zero.

\begin{samepage}
\begin{introthm}
For the smooth ring preparations specified in this paper,
$$\lim_{d\downarrow0}\lim_{T\to\infty}\lim_{P\to\infty}\lim_{\varepsilon\downarrow0}
 \left(\mathcal V_{\varepsilon,P,T,d}(0),\,
 \partial_\lambda\mathcal V_{\varepsilon,P,T,d}(0+)\right)
 =\left(\frac14,n_h\right).$$
The derivative is taken with the number of particles, the size of the ring and the observation time fixed.
\end{introthm}
\end{samepage}

Thus the coefficient predicted by the dressed charge survives a microscopic calculation with a time-dependent barrier. The order of operations is important. A bound on the derivative at zero does not control the remainder uniformly in the size of the system. Nor have we interchanged a large time limit with a microscopic limit.

We can go beyond a derivative by changing the size of the experiment. Keep $g$ fixed and take a circle of length $2\pi$ in $X$, with uniform initial density $n$. Prescribe the final density $n+\varepsilon b(X)$, where $b$ is smooth of mean zero, $b(0)=0$ and $b'(0)>0$. Set the current equal to $-nc$ with $c=c(n)$. This is a shallow crossing. The change in a smoothly weighted count over a macroscopic interval can be of order one, the same size as its fluctuations.

A useful measure of error is the difference of 2 vectors on the initial sea. The first is obtained by evolving the actual centered density reading back to the initial time. The second uses the initial density and current with tests evolved back by the acoustic equations. Their difference is the time integral of the part of the momentum flux omitted in the linear sound law. We call this difference the integrated stress. Its vanishing in norm implies agreement of variances.

\begin{samepage}
\begin{introthm}
Fix $g>0$ and take odd $N$ with $N/(2\pi\ell)=n$. Boost the uniform ground sea by the spatial mean of $-nc/(n+\varepsilon b)$ using a boundary twist. Form the shallow crossing by a smooth density switch in one unit of macroscopic time with the potential determined by the Euler equations and conservation of circulation. For every smooth periodic density test the integrated stress tends to zero in norm through the formation and any hold $T=o(\ell)$. For $T=s\ell$ with fixed $s>0$ the 2 variances of the narrow test $\chi\varphi_d$, with a smooth compact envelope equal to one near zero inside a period, both tend to $\pi n/(4c)$ as $\ell\to\infty$ and then $d\downarrow0$. At these longer times the integrated stress on this same test has strictly positive limiting norm unless $s$ is an integer multiple of $2\pi m_*$, where
$$m_*=\frac{2\sqrt{\pi n/c}}{1+nc'(n)/c}$$
is the effective mass at the end of the sea.
\end{introthm}
\end{samepage}

For a wider probe the variance itself can distinguish the 2 evolutions. For example take $b(X)=\eta\sqrt{\pi n/c}\sin(2X)/(2\pi)$ and count with the weight $\cos X$. At $T=s\ell$ the first correction in $\eta$ to the variance $\pi n/(2c)$ is
$$-\frac{\eta\pi n}{4c}\sin(s/m_*)$$
in the microscopic gas. The acoustic calculation replaces the sine by its argument. Thus the same preparation can give the sharp narrow variance and a different variance on a smooth test of fixed width. The time scale comes from the quadratic term in the energy of a particle moved near the end of the occupied interval. We obtain the limiting evolution on this scale for arbitrary smooth $b$ as above.

The macroscopic hold $s\ell$ corresponds to laboratory time $s\ell^2$. In this experiment $G$ is of order $1/\ell$, so $GT$ has a nonzero limit on the longer scale. For a profile independent of $\ell$ we still lack the microscopic estimate at fixed finite coupling. The 2 questions have different orders of limits.

Why should the late fluctuations forget how the barrier was raised? Fredenhagen and Haag \cite{FH} related late radiation from a collapsing star to a local scaling limit at the formation of the horizon. For a sonic horizon in a condensate, Fabbri and Balbinot \cite{FB} computed the build-up of density correlations after sudden formation, neglecting backscattering. In our problem a slow wave traced back to the formation comes from an increasingly small neighborhood of the horizon. We have to control its coupling to the fast wave over the entire waiting time.

For quantum liquids with position dependent parameters we refer to Brun and Dubail \cite{BD}, Ruggiero, Calabrese, Doyon and Dubail \cite{QGHD}, and Moosavi \cite{Moosavi}. Buljan, Pezer and Gasenzer \cite{BPG} used a differential mapping for the time-dependent gas. Its first order term on the line occurs explicitly in Pezer, Gasenzer and Buljan \cite{PGB}. Cherny and Brand \cite{CB} treated the density response near infinite coupling by weakly interacting fermions. Granet and Essler \cite{GE} studied the strong coupling expansion of dynamical correlations in the uniform gas. We need the variation of the evolution itself in a nonuniform force field on a ring.

The effective fermions of mass $m_*$ and the time scale on which dispersion curvature matters are familiar from nonlinear Luttinger liquid theory, reviewed by Imambekov, Schmidt and Glazman \cite{ISG}. Protopopov, Gutman, Schmitteckert and Mirlin \cite{PGSM} studied the evolution of density pulses in an electron gas. In the Lieb-Liniger gas Urilyon, Scopa, Del Vecchio Del Vecchio and De Nardis \cite{USVD} used a related coherent excitation of the sea to study shock waves. Here we derive the displacement from the formation of the flow and the subsequent dispersive evolution from the finite volume matrix elements. This allows us to compare the fluctuations and the integrated stress in the same experiment.

For a fixed profile there is also a warning from the next order. Moving a uniform gas instantaneously into the correct density and velocity profile gives a stationary acoustic variance with the same first derivative and a strictly positive excess at order $1/g^2$ when the right density differs from $n_h$. We show how to remove that excess by changing the initial wave functions with weights depending on finitely many density readings, then increasing their number. The preparation uses the microscopic gas at fixed coupling. Its subsequent propagation in this argument is acoustic.

The paper is organized as follows. Sections 1-3 treat the sharp acoustic variance, and Sections 4-6 its microscopic first variation. Sections 7 and 8 compare preparations in a rubidium tube. Sections 9 and 10 study the energy bounds and the dynamics at the edges of the Bethe sea. Sections 11 and 12 treat the integrated stress and the variances on the sonic time scale.

\medskip
\noindent\textit{Acknowledgments.} We thank Claude for a detailed report, for pointing out the cancellation in the variance estimate on bounded time intervals and for the computations with a ramp and with finite numbers of atoms.

\setlength{\parskip}{2.55pt plus 2pt minus .8pt}
\section{The gas, the probe and the preparation}\label{gas}

The speed of sound in a thin tube of rubidium depends on the line density and the transverse confinement. We keep the transverse confinement fixed in each experiment and describe the longitudinal motion by a repulsive contact interaction. The laboratory Hamiltonian in units $\hbar=m=1$ is
$$\widehat H=\sum_j\left(-\tfrac12\partial_{x_j}^2+V(t_{\rm lab}/\ell,x_j/\ell)\right)
       +g\sum_{i<j}\delta(x_i-x_j).$$
Here $t_{\rm lab}$ is laboratory time and $g>0$. We use $X=x/\ell$, $t=t_{\rm lab}/\ell$ and $\varepsilon=1/\ell$. For a test $f$ the number reading and its variance are
$$N_\ell(f)=\sum_j f(X_j),\qquad
 {\rm Var}\,N_\ell(f)=\langle |N_\ell(f)-\langle N_\ell(f)\rangle|^2\rangle.$$
Centering matters when the cloud is in motion.

Write $e_g(n)$ for the energy per unit length in the uniform ground state, $\mu=e_g'$ and $c^2=n\mu'(n)$. We use the zero temperature law of Lieb and Liniger \cite{LL} in the normalization of \cite{I,VI}. For example the charge $Z$ is given by
$$ Z(k)=1+\frac1\pi\int_{-Q}^Q\frac{g Z(p)}{g^2+(k-p)^2}\,dp,\qquad
 n=\frac1{2\pi}\int_{-Q}^Q Z(p)\,dp.$$
Then $e_g=\int_{-Q}^Q k^2 Z(k)\,dk/(4\pi)$ and $q^2=n/c=Z(Q)^2/\pi$. We write $e_\infty=\pi^2 n^3/6$. The parameter in the expansion about this gas is $\lambda=1/g$.

\begin{samepage}
\begin{prop}\label{charge}
Uniformly on compact positive density intervals we have
$$e_g(n)=e_\infty(n)(1-4n\lambda+O(\lambda^2)),\qquad
 \frac{\pi q^2}{4}=\frac14+n\lambda+n^2\lambda^2+O(\lambda^3)$$
as $\lambda\downarrow0$, also after any fixed number of density derivatives.
\end{prop}
\end{samepage}

\begin{proof}
After rescaling to $[-1,1]$ the integral operator is analytic near $\lambda=0$ and has norm $O(\lambda)$ on continuous functions. The equation for $n$ determines $Q$ analytically near $\pi n$. The kernel before division by $\pi$ is $\lambda+O(\lambda^3)$, so $Z(k)=1+2n\lambda+O(\lambda^3)$ throughout the interval. Use $Q=\pi n/(1+2n\lambda)+O(\lambda^3)$ in the energy integral and square the endpoint charge.
\end{proof}

We study the smooth solutions of
$$ n_t+(nv)'=0,\qquad v_t+(v^2/2+\mu(n)+V)'=0,$$
where a prime on a field is differentiation in $X$. On the stationary part take $n>0$ bounded away from zero, smooth and constant in both leads. Set
$$v=-\frac{n_h c_h}{n},\qquad V={\rm const}-v^2/2-\mu(n),\qquad
 w=v+c,\quad z=v-c,\quad l=q'/q.$$
We assume $w$ negative to the left of zero, positive to the right, with $G=w'(0)>0$. The speed $z$ is strictly negative. For instance one can take a density increasing through $n_h$ with positive derivative at zero, strictly below $n_h$ on the left and strictly above it on the right, since $nc$ increases with $n$ by \cite{I}. In a fixed smooth guide $l=2\lambda n'+O(\lambda^2)$ at strong coupling.

The sonic point is where the upper sound velocity vanishes. The issue raised by Question 12.4 of \cite{VI} is whether reversing the wave number of a drive across it changes the upstream power by the factor $e^{-2\pi\omega/G}$ in the long wavelength experiment. We use the equal time test of \cite{VIII}. With $\varphi(X)=(1+iX)^{-1}$ and $f_d(X)=f(X/d)$ the desired value is
$$\lim_{d\downarrow0}{\rm Var}\, N(\varphi_d)=\frac{\pi q_h^2}{4}.$$
Here $N$ denotes the macroscopic fluctuation. We take the macroscopic limit on smooth compact tests and extend by continuity before using $\varphi_d$.

\subsection*{The sound waves}

Write $x=(x_1,x_2)^t$ for the test of the density and velocity variations. In density and current variables it tests $\delta n$ against $x_1-vx_2/n$ and $\delta j$ against $x_2/n$. In particular the velocity test at the microscopic level uses the symmetrized current. Put
$$a=(q x_1+x_2/q)/\sqrt2,\qquad b=(q x_1-x_2/q)/\sqrt2.$$
A density measurement has $a=b=qf/\sqrt2$. For the Fourier transform $\widehat f(\xi)=\int e^{-i\xi X}f(X)\,dX$ put
$$V_\pm(f)=\int_{\pm\xi>0}|\xi|\,|\widehat f(\xi)|^2\,\frac{d\xi}{2\pi},\qquad
 D(f)=V_+(f)-V_-(f)=\int\bar f(-i\partial_X)f\,dX.$$
The last identity is used by continuity on $H^{1/2}$. The microscopic calculation on uniform rings in \cite{VII,VIII} gives the cold covariance
$$C_{\rm cold}(a,b)=V_+(a)+V_-(b).$$
In particular $\widehat\varphi(\xi)=2\pi e^\xi\mathbf1_{\xi<0}$ and $V_+(\varphi)=0$, $V_-(\varphi)=\pi/2$. This gives the proposed variance in the uniform gas at the horizon density. The oriented Fourier integrals distinguish the 2 waves for complex probes. Our scalar products are linear on the left.

To find the acoustic variance after a time-dependent preparation, propagate the tests backwards to the uniform gas. Write $\tau$ for elapsed time backwards, and use the coefficients at the corresponding physical time. The linearized equations, integrated by parts, give
$$x_\tau=\begin{pmatrix}v&c^2/n\\n&v\end{pmatrix}x',\qquad
 a_\tau=w a'+(q_\tau/q-wl)b,\qquad b_\tau=z b'+(q_\tau/q-zl)a.$$
Here $q_\tau$ is a partial derivative at fixed $X$. There is no diagonal amplitude factor. For example $q x_1'+x_2'/q=\sqrt2(a'-lb)$. The extra off-diagonal terms during formation are needed even in a region of spatially uniform compression.

On a circle of length $P$ use the same equations with
$$V_\pm^P(f)=2\pi\sum_{\pm j>0}|j||f_j|^2,\qquad
 f_j=P^{-1}\int_0^P f(X)e^{-2\pi ijX/P}\,dX.$$
These are Riemann sums for the line formulas as $P\to\infty$ on fixed compact tests. The constant mode is absent since number and initial circulation are fixed. For a complex final density test the variance so computed agrees with the sum for its real and imaginary parts. Indeed the difference of the form on a column and its conjugate at the uniform end is $\int(\bar x_1(-i\partial_X)x_2+\bar x_2(-i\partial_X)x_1)$. This is preserved by the test equation by integration by parts and is zero for a pure density test.

\subsection*{Forming the flow}

We start in a uniform gas, vary the potential during $-1<t<0$, and keep it fixed for $0\le t\le T$. At $T$ we choose the test. Its backward evolution through the hold of duration $T$ is denoted by $S_T$. The evolution through the ramp from $0$ back to $-1$ is denoted by $R$. At the acoustic level the reading has variance
$$C_T(a,b)=C_{\rm cold}(R S_T(a,b)).$$
We assume a smooth ramp with $n,c$ bounded below by positive constants, all coefficients and their derivatives bounded, and $n,v$ constant in space sufficiently far to the right with $n=n_R$ independent of time there. The velocity there can change with time. At $t=-1$ both $n,v$ are constant in space. One needs these conditions only on the part reached in the backward evolution.

A potential cannot change the circulation of a smooth periodic flow. Also, a uniform initial gas on a very long ring cannot be changed in one unit of time into 2 different densities on entire half lines with bounded currents. We give the construction used here.

\pagebreak[2]
\begin{samepage}
\begin{prop}\label{prepare}
Fix a compact interval of observations about the crossing. There are smooth periodic preparations from density $n_R$ which agree with the given stationary flow on the part reached by these tests during any prescribed hold, for $P$ sufficiently large. On fixed space and time intervals of the ramp their coefficients have smooth limits as $P\to\infty$. These assertions include first derivatives in $\lambda$ at zero for a fixed density profile.
\end{prop}
\end{samepage}

\begin{proof}
Far to the left of the observation interval join the stationary density smoothly to $n_R$. Add a smooth broad compensating bump still farther left so that the resulting positive function $n_*$ satisfies $\int(n_*-n_R)=0$. This is possible with a strictly positive lower bound by increasing the width of the bump. Periodize with the seam far inside the constant part. Put
$$n(t,X)=n_R+\theta(t)(n_*(X)-n_R),\qquad
 j(t,X)=J(t)-\theta'(t)\int_{-\infty}^X(n_*(Y)-n_R)\,dY$$
on the basic interval, using the line profile in the integral. The smooth switch $\theta$ is zero near $-1$ and one near $0$. Choose $J(t)$ by
$$\int_0^P\frac{j(t,X)}{n(t,X)}\,dX=-n_hc_h\int_0^P\frac{dX}{n_*(X)}.$$
The continuity equation holds, $J=-n_hc_h$ at the end, and $v=j/n$ has constant circulation. We obtain a periodic potential by
$$V'=-v_t-vv'-\mu'(n)n'.$$
The initial velocity is the mean final velocity and the initial potential is constant. The formula for $J$ is a quotient with denominator $P/n_R+O(1)$. Thus $J(t)=-n_hc_h+O(1/P)$ smoothly, including the asserted parameter derivatives. This also proves convergence of the potential locally after choosing its additive constant.

In backward time both test speeds $-w,-z$ point to the right on the left of the sonic point. A left boundary to the left of the tests cannot be reached during the hold. On the right keep the seam beyond the distance traveled in the given time. The ramp lasts one unit and the speeds on it are bounded independently of $P$. The left modification may be made as far away as required.
\end{proof}

The return to the initial density can create another sonic point on the ring. It plays no role in the line limit of the acoustic tests. In the many body problem we take the large ring limit only after the fixed ring calculation.

\subsection*{Propagation through the ramp}

For a smooth pair of distinct speeds bounded apart and a smooth coupling on a bounded time interval, let $R_0$ denote the 2 uncoupled test transports. Each component of $R_0$ is composition with a smooth increasing diffeomorphism with derivative bounded above and below by positive constants.

\begin{samepage}
\begin{lem}\label{ramp}
For a ramp as above one has
$$\|(R-R_0)(a,b)\|_{H^1}\le C\|(a,b)\|_2$$
with a constant depending only on the time interval, the speed separation and fixed smooth bounds.
\end{lem}
\end{samepage}

\begin{proof}
Integration of the squared equations gives the $L^2$ bound by Gronwall's inequality. Write one equation as $a_\tau=r a'+C_1 b$ and the other as $b_\tau=u b'+C_2 a$. Along $X_\tau=-r$ the correction is the integral of $C_1 b$. Differentiation in the initial position brings in a bounded Jacobian $J$ and a term $JC_1 b'$. Along this same path
$$\frac{d}{d\tau} b(\tau,X(\tau))=(u-r)b'+C_2 a.$$
Substitute and integrate by parts in $\tau$ with coefficient $JC_1/(u-r)$. The endpoints and all the remaining integrals are bounded in $L^2$ by the initial $L^2$ norm, by the bounds on the Jacobian and its inverse. Exchange the 2 equations for the other correction.
\end{proof}

A fast packet far enough out on the right passes through this ramp by translation alone. A slow packet concentrated near zero has small $L^2$ norm even when its half derivative norm has a nonzero limit. These 2 observations explain the effect of formation.

\section{Acoustic propagation and the stationary covariance}

On the stationary guide our equations reduce to
$$a_\tau=w(a'-lb),\qquad b_\tau=z(b'-la).$$
The usual positive energy in the subsonic lead degenerates at zero and changes sign to the left. We use a different energy. It is allowed to decrease because we want to measure how long the waves can interact.

\begin{samepage}
\begin{thm}\label{energy}
Let $K$ be a compact interval containing zero and the support of $l$ in its interior. With $F=(a,b)$ we have
$$\sup_{\tau\ge0}\|S_\tau F\|_2^2+
 \int_0^\infty\!\int_K |S_\tau F|^2\,dX\,d\tau\le C_K\|F\|_2^2.$$
If $F$ is supported in $K$, the $L^2(K)$ norm decays exponentially. No smallness condition on $l$ is required.
\end{thm}
\end{samepage}

\begin{proof}
Choose a smooth positive integrable $p$ with $p>|l|$ everywhere. Put
$$m(X)=\exp\left(-2\int_0^X p\right),\qquad
 A=\frac{1-m}{2w},\qquad B=-\frac{1+m}{2z}.$$
Both weights are bounded above and below by positive constants. At zero the quotient for $A$ has value $p(0)/G$. Direct differentiation gives
$$\partial_\tau(A|a|^2+B|b|^2)
 =\partial_X(Aw|a|^2+Bz|b|^2)
 -m\left(p(|a|^2+|b|^2)-2l\,{\rm Re}(\bar a b)\right).$$
The last bracket dominates $(p-|l|)(|a|^2+|b|^2)$. Integrate first on the line. The estimate follows since the lower bound is strict on $K$.

For initial support in $K$, no wave enters at the left endpoint and no slow wave enters at the right endpoint. This follows by free propagation outside $K$. At the right endpoint $Bz<0$, so the boundary term for the interval is favorable. Its weighted energy therefore satisfies a strict exponential differential inequality. The calculation on smooth tests extends by approximation.
\end{proof}

The following coordinates make it possible to measure the waves after the interaction. Use
$$w S'=G S,\qquad S(0)=0,\quad S'(0)=1,\qquad U'=-1/z,\quad U(0)=0.$$
In fact $S=X\exp(\int_0^X(G/w-1/Y)\,dY)$, with $w=w(Y)$ inside the integral. The integrand is smooth across zero. Both $S,U$ increase onto the whole line. The slow wave moves by dilation in $S$, the fast one by translation in $U$.

\subsection*{Following one wave}

Use $r=w$ or $z$, with $u$ the other speed. Write $f_\tau,g_\tau$ for the components at elapsed time $\tau$, in that order. On each slow ray put $y_w=G^{-1}\log|S|$, and put $y_z=-U$. Then $y_r'=1/r$. Each of these coordinates has range $\mathbb R$. With $X_s=y_r^{-1}(\eta-s)$, the correction to free transport is
$$P_r(T,\eta)=\int_0^T C(X_s)g_s(X_s)\,ds,\qquad C=-rl.$$
In particular $f_T(X)=f_0(y_r^{-1}(y_r(X)+T))+P_r(T,y_r(X)+T)$. For $w$ keep the corrections on the 2 rays separate.

\begin{samepage}
\begin{lem}\label{profile}
The corrections converge in $H^{1/2}(d\eta)$ as $T\to\infty$ and satisfy
$$\sup_{T\ge0}\|P_r(T)\|_{H^1(d\eta)}
 \le C_K\|l\|_{C^1}(1+\|l\|_\infty)\|F\|_2.$$
Here the constant can be taken uniform for the fixed density guide at large coupling.
\end{lem}
\end{samepage}

\begin{proof}
For a bounded function $L$ supported on $K$, Cauchy-Schwarz with measure $|r(X_s)|\,ds$ on this support gives
$$\left\|\int_{T_1}^{T_2}r(X_s)L(X_s)g_s(X_s)\,ds\right\|_{L^2(d\eta)}^2
 \le |K|\|L\|_\infty^2\int_{T_1}^{T_2}\!\int_K |g_s|^2\,dX\,ds.$$
Indeed the path is monotone and $|d\eta|=|dX|/|r|$. Thus we have convergence in $L^2$.

Differentiation in $\eta$ introduces the factor $r$ in front of the spatial derivative. Along the path $d_s g_s=(u-r)g_s'-ul f_s$. With $D_0=Cr/(u-r)$ this gives
$$\partial_\eta P_r=[D_0(X_s)g_s(X_s)]_0^T
   +\int_0^T\left(r(C'+D_0')g_s+D_0 u l f_s\right)(X_s)\,ds.$$
The integrands have the required factor $r$. At the endpoints $D_0/\sqrt{|r|}$ is bounded. Apply Theorem \ref{energy}, then interpolate for convergence. For uniformity one can take a common $p$ in that proof and use the smooth bounds on $w,z$ and the strict slope and separation at $\lambda=0$.
\end{proof}

There is a useful distinction between the regularities obtained for the 2 waves. In the $U$ coordinate the correction has an ordinary square integrable derivative. For the slow wave we have such a derivative in the logarithm of the distance from zero.

\subsection*{The covariance selected by formation}

Write $P_r(\infty)$ for the profiles just obtained. Define
$$\begin{aligned}
 A(Y)&=a(S^{-1}Y)+P_w(\infty,G^{-1}\log |Y|),\\
 B(Y)&=b(U^{-1}Y)+P_z(\infty,-Y).
\end{aligned}$$
In the first line we choose the correction according to the sign of $Y$. Values at a single point can be ignored. We use the seminorm
$$[f]^2=V_+(f)+V_-(f)=\frac1{2\pi}\iint
      \frac{|f(X)-f(Y)|^2}{(X-Y)^2}\,dX\,dY.$$
The completion for this seminorm, with constants immaterial, suffices for $A$.

\begin{samepage}
\begin{lem}\label{pull}
The maps $P\mapsto P(y_r(X)+T)$ are bounded from $H^{1/2}(d\eta)$ to $H^{1/2}(dX)$ uniformly in $T$, extending by zero on the opposite slow ray. The map $P\mapsto P(G^{-1}\log |Y|)$ on one ray is bounded to the space with seminorm $[\,\cdot\,]$. The free transports of the initial tests are bounded on $H^{1/2}$ uniformly for $T\ge0$.
\end{lem}
\end{samepage}

\begin{proof}
For the first assertion the $L^2$ bound follows from bounded $r$. On a slow ray write $x=y_w^{-1}$. In the difference integral the new kernel is
$$\frac{|x'(\eta)x'(\zeta)|}{(x(\eta)-x(\zeta))^2}.$$
Since $|(\log |x'|)'|=|w'(x)|$ is bounded, this is at most $C/|\eta-\zeta|^2$ for distances at most one. For larger distances it has uniformly bounded integral in $\zeta$, by integration of the reciprocal difference and comparison of $|x(\eta\pm1)-x(\eta)|$ with $|x'(\eta)|$. The other ray costs at most a constant times $\int |P|^2$ since $|w(X)|/|X|$ is bounded. The same proof with $x=\pm e^{G\eta}$ gives the seminorm assertion. For $z$ use the bi-Lipschitz change of variable.

For free transport write $\Phi_t$ for the flow of $r$ and change variables by $\Phi_{-T}$ in the difference integral. Its Jacobian $J$ is $r(\Phi_{-T}X)/r(X)$ and is uniformly bounded. For the slow wave this follows from motion towards zero and $|w|\asymp\min(1,|X|)$. Also
$$(\log J)'=\frac{r'(\Phi_{-T}X)-r'(X)}{r(X)}$$
is uniformly bounded by smoothness at the simple zero and away from it. The same kernel argument on the full line now gives the last assertion.
\end{proof}

Thus an error measured in the traveling coordinates stays small even when a packet is compressed for an arbitrarily long time.

\begin{samepage}
\begin{thm}\label{formation}
For every $F=(a,b)\in H^{1/2}(\mathbb R)^2$ the limit of the prepared acoustic variance is
$$C_\infty(F)=V_+(A)+V_-(B).$$
It is invariant under the stationary evolution. It is unchanged by varying the smooth formation with the stated properties on the right.
\end{thm}
\end{samepage}

\begin{proof}
First take smooth compact data. Lemmas \ref{profile} and \ref{pull} give
$$ S_T F=\left(A(e^{GT}S(X)),B(U(X)-T)\right)+o_{H^{1/2}}(1).$$
For the slow profile we can keep $a\circ S^{-1}$ and approximate each correction by a smooth compact function of the logarithmic coordinate. For the fast profile use smooth compact approximants in $H^{1/2}$. These approximations cost arbitrarily little uniformly in $T$ in the physical norm and in the limiting seminorms.

For these approximants the fast wave eventually lies entirely in the right uniform lead. The ramp there just translates it. The affine change from $U$ to $X$ preserves both oriented seminorms. The slow wave has $L^2$ norm $O(e^{-GT/2})$, so Lemma \ref{ramp} allows us to keep just its uncoupled transport. It is then $A(e^{GT}S(\Psi(X)))$ with $\Psi$ a smooth increasing diffeomorphism. Translate the zero of $\Psi$ to the origin and rescale by $e^{-GT}$. On a common compact support the result converges smoothly to $A$ composed with a positive linear scaling. This proves the formula on compact data.

The free terms in $A,B$ are bounded for the seminorm by Lemma \ref{pull}, taking the limit first on compact data. Together with the uniform bounds for $R S_T$ this proves the formula by approximation. Invariance follows by replacing $T$ by $T+t$ for any fixed $t$. All arguments may be made for compact data first on a guide with the left extension in Proposition \ref{prepare}. Its role disappears once the 2 packets have separated.
\end{proof}

The fast incoming wave from the right is cold in this covariance. Indeed a fast test supported in the right constant region moves away from the support of $l$ and gives just the negative Fourier energy. The slow part has come from a shrinking neighborhood of the sonic point, where a finite formation acts on it by a change of scale.

\section{The sharp density variance}

For a density test write $C_\infty^N(f)=C_\infty(qf/\sqrt2,qf/\sqrt2)$. The decoupled answer uses only changes of coordinates. We first estimate their effect.

\begin{samepage}
\begin{lem}\label{kernel}
For $Y=S,U$ one has
$$\left|[f\circ Y^{-1}]^2-[f]^2\right|\le C\|f\|_2^2,\qquad
 D(f\circ Y^{-1})=D(f)$$
for $f\in H^{1/2}(\mathbb R)$.
\end{lem}
\end{samepage}

\begin{proof}
Both $(\log Y')'$ and $(\log Y')''$ are bounded, by smoothness at zero and the affine or exponential form in the leads. Taylor expansion around the midpoint for $|X-Z|\le1$ gives
$$\frac{Y'(X)Y'(Z)}{(Y(X)-Y(Z))^2}=\frac1{(X-Z)^2}+O(1).$$
For larger distances both kernels have uniformly bounded integrals in $Z$ as in Lemma \ref{pull}. Use the difference integral. The signed form is invariant by substitution on compact tests, hence by continuity.
\end{proof}

The slowly moving component of our particular complex probe is small in its selected Fourier half. For the fast component we use the full derivative gained in the $U$ coordinate.

\begin{samepage}
\begin{thm}\label{sharp}
For a fixed smooth stationary guide as above,
$$C_\infty^N(\chi\varphi_d)=\frac{\pi q_h^2}{4}+O(d)$$
for $\chi=1$ or a smooth real compact envelope equal to one near zero. The constants stay bounded for the fixed density profile at large coupling.
\end{thm}
\end{samepage}

\begin{proof}
Put $f=q\chi\varphi_d/\sqrt2$. Then $\|f\|_2=O(\sqrt d)$ and
$$D(f)=-\frac12\int q^2\chi^2\frac{d^3}{(X^2+d^2)^2}\,dX
       =-\frac{\pi q_h^2}{4}+O(d^2).$$
Use the even kernel and subtract the constant and linear terms near zero. Also $V_+(f)=O(d)$ since $V_+(\varphi_d)=0$. Indeed $(q\chi-q_h)\varphi_d$ has $L^2$ norm $O(d)$ and derivative norm $O(\sqrt d)$ by splitting at $|X|=d,1$. Apply interpolation.

Write $A_0=f\circ S^{-1}$, $B_0=f\circ U^{-1}$. Lemma \ref{kernel} gives $V_+(A_0)=O(d)$ and $V_-(B_0)=\pi q_h^2/4+O(d)$. By Lemmas \ref{profile} and \ref{pull}, $[A-A_0]=O(\sqrt d)$, so $V_+(A)=O(d)$. For the fast term $\|B-B_0\|_{H^1}=O(\sqrt d)$. Its mixed pairing with $B_0$ in $V_-$ costs at most
$$\|B_0\|_2\|(B-B_0)'\|_2=O(d)$$
by Plancherel. This proves the estimate.
\end{proof}

For the slow branch alone the same argument gives the full cold tangent
$$\lim_{d\downarrow0} C_\infty(a_d,0)=V_+(a)\qquad (a\in H^{1/2}).$$
In particular the map $W$ of \cite{VIII} satisfies $W\varphi=0$ in the prepared acoustic state. This conclusion includes the interaction between the 2 sides of zero. Assigning separate variances to the restrictions of $\varphi$ to the 2 rays would lose that interaction.

At $\lambda=0$ the mixing disappears. For $w=\tanh X$, $z=-\sqrt{4+\tanh^2 X}$ the free coordinates are $S=\sinh X$ and $U=\operatorname{arsinh}(\sqrt5\sinh X/2)/\sqrt5$. These give exactly the 2 terms in the microscopic variance of \cite{VIII}. In this example the ends are asymptotically constant and the coordinate identities can be checked directly.

\subsection*{Uniformity in the waiting time}

The compression can also be performed before the long hold. The following estimate concerns the full ramp and hold experiment.

\begin{samepage}
\begin{thm}\label{uniform}
For a smooth formation with bounded coefficients as in Section \ref{gas}, put $f=q\chi\varphi_d/\sqrt2$ as above. Then
$$\sup_{T\ge0}\left|C_T(f,f)-\frac{\pi q_h^2}{4}\right|\le C d$$
for $0<d\le1$, with the constant allowed to depend on the ramp.
\end{thm}
\end{samepage}

\begin{proof}
First consider the 2 uncoupled transports including the ramp. For the hold the change of variables in the difference kernel uses $\Phi_{-T}$ from Lemma \ref{pull}. In addition to the bound on $(\log J)'$ we have a uniform bound on $(\log J)''$. Indeed away from the zero of the speed differentiate the formula there, using the bound on $J$. Near zero use
$$S(\Phi_{-T}X)=e^{-GT}S(X),\qquad
 \log J=-GT+\log S'(X)-\log S'(\Phi_{-T}X).$$
The flow stays near zero and $\Phi_{-T}''=J(\log J)'$ is bounded. Composition on the left with the inverse ramp map preserves both logarithmic derivative bounds since that map is smooth with bounded derivatives and is bi-Lipschitz. Thus the proof of Lemma \ref{kernel} applies with constants independent of $T$.

The free slow test has positive Fourier energy $O(d)$, the free fast test has negative Fourier energy $\pi q_h^2/4+O(d)$, and both have $L^2$ norm $O(\sqrt d)$. The hold correction to the slow test has $H^{1/2}$ norm $O(\sqrt d)$ by Lemmas \ref{profile} and \ref{pull}. The fast correction has $H^1$ norm $O(\sqrt d)$ by the uniform $H^1$ bound in the traveling coordinate and the bounded change by $U$. The uncoupled ramp preserves these bounds. Its additional mixing has $H^1$ norm $O(\sqrt d)$ in both components by Lemma \ref{ramp} and Theorem \ref{energy}. Now pair the fast correction with the free term by moving one full derivative to the correction, as in Theorem \ref{sharp}. This proves the estimate.
\end{proof}

On any bounded interval of waiting times we can see a cancellation hidden by the last Cauchy-Schwarz estimate. We give the argument for the compact probe.

\begin{samepage}
\begin{prop}\label{boundedwait}
For a smooth real compact envelope $\chi$ with $\chi(0)=1$ and any finite $T_0$ we have
$$\sup_{0\le T\le T_0}\left|C_T(f,f)-\frac{\pi q_h^2}{4}\right|
 \le C_{T_0}d^2\log(2/d),\qquad f=q\chi\varphi_d/\sqrt2,$$
for $0<d\le1$ under the hypotheses of Theorem \ref{uniform}.
\end{prop}
\end{samepage}

\begin{proof}
Put $E=d\sqrt{\log(2/d)}$. The transform of $\varphi_d$ gives $\|f\|_{H^{-1/2}}\le CE$ by smooth multiplication. Also $V_+(f)=O(d^2)$, since convolution with the transform of $q\chi$ gives $|\widehat f(\xi)|\le C_jd(1+\xi)^{-j}$ for $\xi>0$. For any of the free transports on this bounded interval we still have $V_+=O_{T_0}(E^2)$. Indeed the kernel difference in Lemma \ref{kernel} is smooth on the support square and has integral zero in $Z$ on the line. It is the $Z$ derivative of
$$\frac{Y'(X)}{Y(X)-Y(Z)}-\frac1{X-Z},$$
which extends smoothly across $Z=X$ and vanishes at both infinities. Here $Y$ is the characteristic map, extended if necessary to a smooth increasing diffeomorphism of the line with derivative bounded above and below by positive constants. Thus only the mixed term in the difference integral remains. A smooth kernel cut off to the support square bounds it by $C_{T_0}\|f\|_{H^{-1/2}}^2$. The assertion follows from invariance of $D$.

The difference of the coupled and free transports maps $H^{-1/2}$ to $H^{1/2}$ on every subinterval with a common bound. Indeed Lemma \ref{ramp} gives $L^2$ to $H^1$ also for the adjoint difference. The adjoint equations run in reverse time, with the couplings transposed and additional diagonal terms from differentiating the speeds. Smooth integrating factors along the characteristics remove these diagonal terms in both systems. Duality and interpolation prove the assertion. This applies also to one integration of an opposite free wave against any smooth coefficient, by setting one coupling to zero. Hence the positive Fourier energies of both final components are $O_{T_0}(E^2)$.

It remains to estimate the signed form of the fast component. Write $a_\tau=w a'+C_1 b$, $b_\tau=z b'+C_2 a$ over the whole backward interval $[0,S]$, starting with $(f,f)$. On $X_\tau=-z$, $X(0,Y)=Y$, put $J=X_Y$, $H=JC_2/(w-z)$ and $\delta(Y)=b(S,X(S,Y))-f(Y)$. Differentiation in $Y$ and integration by parts as in Lemma~\ref{ramp} give
$$\delta'=[Ha]_0^S+\int_0^S\big((JC_2'-\dot H)a-H C_1 b\big)\,d\tau,$$
with coefficients and waves evaluated on the path and the dot denoting differentiation along it. At $S$ the gas is uniform and $C_2=0$. Replacing $a,b$ under the integral by their free transports costs $O_{T_0}(E)$ in $H^{1/2}$. Here the changes of coordinates along the paths are bounded on $H^{1/2}$ by interpolation. The integral of the free slow wave has the same bound by the triangular case just proved. The free fast wave on the path is $f(Y)$. Together with the lower endpoint it gives a real smooth multiple of $f$. Consequently
$$\|\delta\|_{H^{1/2}}\le C_{T_0} E,\qquad
 \delta'=m f+e,\quad m\ {\rm real},\quad \|e\|_{H^{1/2}}\le C_{T_0} E.$$
In $D(f+\delta)-D(f)$ the mixed term from $m$ is $2\,{\rm Re}\int\bar f(-im f)=0$. Pairing the error by duality and estimating $D(\delta)$ now costs $O_{T_0}(E^2)$. Use $V_-=V_+-D$ and the expansion of $D(f)$ in Theorem \ref{sharp} to conclude.
\end{proof}

The constants in Proposition \ref{boundedwait} involve the derivatives of the characteristic maps over the whole experiment. Theorem \ref{uniform} gives a bound independent of the duration. An abrupt change of the state at the start of the hold can affect the answer even after arbitrarily long waiting.

\section{The contact condition and the free evolution}

We now turn to the actual gas. The object of the calculation is a derivative taken before any change in the number of atoms. On a circle of circumference $P$ in the scaled coordinate write
$$\bar n=N\varepsilon/P,\qquad p=-i\varepsilon\partial_X+\beta,\qquad
 i\varepsilon\partial_t\psi=H_\lambda(t)\psi.$$
Use odd $N$, periodic wave functions and a uniform vector potential $\beta=\beta(\lambda)$, constant in time. This implements the chosen boost of the zero momentum sea, equivalently a twisted boundary condition. We follow that sea even if a different winding would have lower energy. The Hamiltonian in an ordered chamber is
$$H_\lambda(t)=\sum_{j=1}^N(p_j^2/2+V_\lambda(t,X_j)).$$
Here $V_\lambda$ denotes the potential at parameter $\lambda$, taken constant in space initially. The initial state is the uniform zero momentum ground state before the boost. On an adjacent collision face bounding $X_i<X_{i+1}$ the contact condition is
$$\psi=\lambda\varepsilon(\partial_{i+1}-\partial_i)\psi
      =-\sqrt2 \lambda\varepsilon\partial_\nu\psi,$$
with outward unit normal $\nu$. It follows by integrating across the delta interaction and using bosonic symmetry. At $\lambda=0$ we extend with alternating signs, as in the correspondence of Girardeau \cite{Girardeau}. Odd $N$ makes the cyclic permutation at the seam even.

Assume $V_\lambda,\beta(\lambda)$ smooth up to $\lambda=0$. We use a dot for their derivative in $\lambda$ at zero, and suppress the parameter at zero. Put
$$s(X)={\rm sign}(X)-2X/P\quad(-P<X<P),\qquad s(0)=0,$$
extended periodically. This function has mean zero. Define
$$W_j=\sum_{i\ne j}s(X_j-X_i),\qquad
 D_0=\varepsilon\sum_j W_j\partial_j-\bar n(N-1),\qquad
 K_{\rm rel}=\frac12\left(\sum_j p_j^2-\frac1N\left(\sum_jp_j\right)^2\right).$$
The rank of a particle in the chamber enters through $W_j$. The sign part of $D_0$ is the first order differential operator on the line in equation (4) of Pezer, Gasenzer and Buljan \cite{PGB}. The linear part of $s$ restores periodicity, the scalar term is half the divergence, and $\sum W_j=0$. Commuting this operator with the external potential gives the force term below.

\begin{samepage}
\begin{thm}\label{variation}
Let $\psi$ be the free alternating solution from the filled consecutive modes, and choose the initial phases consistently. At fixed $P,N,\varepsilon$ on every bounded time interval starting at the preparation time $t_0$,
$$\psi_\lambda=\psi+\lambda(D_0\psi+\eta)+O_{L^2}(\lambda^{3/2})$$
on the ordered chamber, with the same normalization on each side. Here $\eta(t_0)=0$ and the alternating evolution is
$$i\varepsilon\partial_t\eta=H_0(t)\eta+B(t)\psi,\qquad
 B=\sum_j(\dot\beta p_j+\dot V(X_j))-4\bar n K_{\rm rel}
       -\varepsilon\sum_j W_j V'(X_j).$$
The error constant may depend on the ring, the particle number and the time interval.
\end{thm}
\end{samepage}

\begin{proof}
Away from the faces the derivative matrix of the vector $\varepsilon W$ is $-2\bar n$ times the orthogonal projection off the constant vector. Its divergence is $-2\bar n(N-1)$. Thus $D_0$ is skew in pairings of functions vanishing on the faces, and in the interior
$$[H_0,D_0]=-4\bar n K_{\rm rel}-\varepsilon\sum W_j V'(X_j).$$
The boost term commutes with $D_0$. At a simple collision $W_{i+1}-W_i=2$ on the chamber side and the tangential derivatives of $\psi$ vanish. Hence $D_0\psi=-\sqrt2\varepsilon\partial_\nu\psi$ on that face. The same holds at the circular seam by periodicity.

First check the initial state with the boost removed. The free sea $\psi_0=\psi(t_0)$ is a real Dirichlet ground vector on the chamber with the cyclic identification. Its total momentum vanishes. The trial vector $\psi_0+\lambda D_0\psi_0$ has bulk residual $O(\lambda^2)$ at energy $E_0-4\lambda\bar n E_0$ for the kinetic operator. Its norm is $1+O(\lambda^2)$. In the boundary condition written as $\partial_\nu+1/(\sqrt2 \lambda\varepsilon)$ its residual is $O(\lambda)$ in the face $L^2$ norm. In the dual norm of the positive form of the Hamiltonian shifted by a sufficiently large constant this costs $O(\lambda^{3/2})$. Indeed the boundary term in the form is $\varepsilon/(2\sqrt2 \lambda)$ times the sum of squared traces, with $\varepsilon$ fixed.

The first Dirichlet eigenvalue is simple by the alternating description. The first 2 Robin eigenvalues converge to their Dirichlet values by the variational principle and compactness. In detail the Dirichlet trial spaces give the upper bounds, while vectors of bounded form norm are bounded in $H^1$ and their traces tend to zero. Strong $L^2$ compactness then gives the lower bounds. The gap stays positive. In the eigenbasis the residual controls the $L^2$ norm off the first eigenvector since $(E+C)/|E-E_0+4\lambda\bar n E_0|^2$ is bounded there. This proves the claimed initial approximation. Adding a constant boost leaves this chosen vector unchanged.

For the evolution the free solution is smooth. The alternating extension of $B\psi$ is in $H^2$ together with its time derivatives. For the only nonsmooth term pair the summands to get
$$\sum_j W_j V'(X_j)=
 \sum_{i<j}s(X_i-X_j)(V'(X_i)-V'(X_j)).$$
At each pair face multiplication by $\psi$ gives a smooth factor times $(X_i-X_j)|X_i-X_j|$ locally, plus smooth terms. There is no singular second derivative measure. This argument works term by term also near multiple collisions. The free propagator preserves $H^2$ on bounded intervals by the free kinetic evolution and iteration in the smooth potential. Duhamel's formula gives $\eta\in H^2$ and the differentiated equation gives the same for $\partial_t\eta$, with initial datum $B(t_0)\psi_0/(i\varepsilon)$ for that derivative.

The trial solution in the statement now has bulk residual $O(\lambda^2)$ by the commutator calculation. The Robin residual is $O(\lambda)$ since $\eta$ is alternating. These bounds hold also after one time derivative, using the equation for the bulk residual after cancellation. Denote the full residual in the form dual by $r(t)$. With $C$ large and fixed, put $b=(H_\lambda+C)^{-1}r$. Then $b,\partial_t b$ have form norm $O(\lambda^{3/2})$, since only the bounded potential depends on time. For the propagator $U_\lambda(t,s)$ integrate $U_\lambda(t,s)(H_\lambda(s)+C)b(s)$ in $s$ using
$$i\varepsilon\partial_s U_\lambda(t,s)=-U_\lambda(t,s)H_\lambda(s).$$
The endpoints and the terms containing $b,\partial_s b$ are $O(\lambda^{3/2})$ in $L^2$. The integration by parts holds weakly against solutions starting in the operator domain, then by density. Together with the initial estimate this proves the formula.
\end{proof}

There are 2 contributions to the derivative of a density experiment. In the free evolution we insert the perturbation $B$. At the time of observation we must also change the observable.

\begin{samepage}
\begin{prop}\label{observable}
For a smooth test $f$, the extra observable to be inserted once in differentiating the reading is
$$[N_\ell(f),D_0]=-\varepsilon\sum_j W_j f'(X_j).$$
For the derivative of the variance the same rule applies in both positions of the centered covariance.
\end{prop}
\end{samepage}

\begin{proof}
Move $D_0$ across the pairing with $\psi$. There is no boundary term since $\psi$ vanishes on the faces. The commutator is a derivation on products, and differentiating the product of means gives exactly the centering terms.
\end{proof}

The contribution involving $V'$ in Theorem \ref{variation} is absent in a uniform gas. It is of the same macroscopic order as the change of kinetic energy in the experiment considered here.

\subsection*{Free evolution at the 2 edges}

Keep the macroscopic circle $P$ and the time interval fixed. We write $d\Gamma(A)=\sum_j A_j$ for the sum of a one particle operator, and $\Pi$ for the initial projection onto $|j|\le(N-1)/2$ in the Fourier basis. Carry free observables back to the initial time by one particle conjugation. The corresponding classical flow is
$$dX/dt=p,\qquad dp/dt=-V'(t,X).$$
Its initial strip is $\beta-\pi\bar n<p<\beta+\pi\bar n$. We use kinetic momentum at $\lambda=0$.

For a real symbol $a$ let $a_\pm$ be its restrictions to the initial edges after carrying it back by this flow. For real readings put
$$\mathcal C(a,b)={\rm Re}\sum_{j>0}j
 \left((a_+)_j\overline{(b_+)_j}+(a_-)_{-j}\overline{(b_-)_{-j}}\right).$$
For a complex density variance we add the results for the real and imaginary parts. We only need the real symmetric covariance in the following calculation.

\begin{samepage}
\begin{lem}\label{free}
For smooth multiplication tests, momenta and their fixed products, transported for bounded times, we have
$$\varepsilon\langle d\Gamma(A)\rangle\longrightarrow
       \int a\,d\mu_0,\qquad
 {\rm Cov}(d\Gamma(A),d\Gamma(B))\longrightarrow\mathcal C(a,b),$$
where $d\mu_0=dX\,dp/(2\pi)$ on the initial strip and the integrand in the first formula is pulled back. The same rules apply to $i[A,B]/\varepsilon$ with symbol $\{b,a\}=b_Xa_p-b_pa_X$, using the pulled back symbols.
\end{lem}
\end{samepage}

\begin{proof}
We detail the estimates behind this semiclassical step because an error small in a normalized trace need not be small in the covariance. Put $k_j=2\pi j/P$, $p_j=\beta+\varepsilon k_j$. Quantize a symbol with Fourier coefficients $a_r(p)$ by
$$({\rm Op}\,a)_{ij}=a_{i-j}((p_i+p_j)/2).$$
For symbols whose derivatives have a common polynomial growth bound in $p$, the entries decrease faster than any power of $|i-j|$ with a fixed polynomial weight in momentum. Multiplication of matrices gives the coefficient at index $m$ as
$$\sum_{r+s=m}a_r(p+\varepsilon k_s/2)b_s(p-\varepsilon k_r/2).$$
Taylor expansion gives the product and commutator rules, with errors $O(\varepsilon)$ for the product and $O(\varepsilon^2)$ for the divided commutator after the leading terms. The bounds hold between weighted Fourier spaces with norms $\|\langle p\rangle^j f\|_2$, $\langle p\rangle=(1+p^2)^{1/2}$, allowing a fixed loss of weights. Indeed every fixed power of the Fourier indices is summable after taking sufficiently many $X$ derivatives. For the quadratic kinetic energy the divided commutator is exact.

Here are details on transporting these rules. For a terminal observable solve the backward symbol equation by the classical flow. All positive order derivatives of the flow are bounded on bounded time intervals by the variational equations, and momentum changes by a bounded amount. The error in the Heisenberg equation is of order $\varepsilon^2$. To improve it, solve the same transport equation with source the negative of that error coefficient and zero terminal data, adding this correction times $\varepsilon^2$. Iterating the odd commutator expansion gives a finite sum through any desired order. The sources involve only derivatives of the potential and of preceding symbols. All symbols grow at most like a fixed power of momentum with their derivatives. For a transported multiplication test they are bounded with bounded derivatives, and for transported momentum only the initial linear term is unbounded. The free propagator is uniformly bounded in each fixed weighted norm by commuting integer powers of momentum with $V$, using $[p,V]=-i\varepsilon V'$, and duality. Integrating the residual therefore gives a remainder $O(\varepsilon^m)$ in the indicated weighted operator norms for arbitrarily large fixed $m$. This justifies taking also products and a divided commutator of transported observables. For bounded symbols from multiplication tests the remainder holds in ordinary operator norm as well.

The mean follows by summing diagonal entries. The Slater covariance before taking its real part is a trace between the occupied and empty spaces, for instance $\operatorname{Tr}\Pi A(1-\Pi)B\Pi$. At fixed displacement $j>0$ just $j$ modes at the upper edge can leave the strip, and likewise at the lower edge with displacement $-j$. The entries tend to the indicated Fourier coefficients. The bound by $|j|$ times rapid decay permits summation. The high order remainders cost at most a constant times $\varepsilon^m N$ with enough weights, since $\Pi$ has bounded momenta. This proves the lemma.
\end{proof}

We record 2 consequences. If $C$ is a fixed smooth density test transported to the initial time, then
$$\|[C,\Pi]\|_1+\|\langle p\rangle^j(1-\Pi)C\Pi\|_1\le C_j$$
for every fixed integer $j\ge0$, with trace norms on the left. Indeed summing the absolute values of crossing entries uses exactly the same bound, and the remainders have rank at most $N$ on an occupied input. Also for a Fourier multiplication $M_r=e^{ik_r X}$ and a smooth density test transported to its time,
$$\|[M_r,C]\|\le C_0\min(1,\varepsilon |r|).$$
Use the difference of 2 shifted symbol entries and sum the diagonals. The case $r=0$ is exact.

\section{Pair interactions and the effective Hamiltonian}

Let $\mu_t$ be the transported strip measure. For a density reading at the final time let $b$ denote its symbol transported backwards to time $t$. Consider there a perturbation
$$\frac{\varepsilon}{2}\sum_{i,j}K(X_i,p_i;X_j,p_j)$$
with symmetric kernel. For products of 2 observables use symmetric ordering on a common particle. Write $K*\mu$ for integration in the second variable. For a measure $\mu$ near $\mu_t$ define
$$\mathcal L_b(\mu)=\int\{b,K*\mu\}\,d\mu.$$
A differential of a scalar functional of $\mu$ is a test function, up to constants when mass is fixed.

\begin{samepage}
\begin{lem}\label{pair}
For a finite sum of smooth separated products of multiplication tests and momenta the insertion of the perturbation by $i[\,\cdot\,,d\Gamma({\rm Op}\,b)]/\varepsilon$ in a centered covariance with a second smooth final density reading has limit given by Lemma \ref{free} with first test $d\mathcal L_b(\mu_t)$. This holds also for the kernels
$$K=4pp'/P,\qquad K=-s(X-Y)(V'(X)-V'(Y))$$
where $p'$ denotes momentum at $Y$ and the transported edges are smooth graphs. For an observable correction with the same pair form and no commutator, the first test is $K*\mu_t$.
\end{lem}
\end{samepage}

\begin{proof}
We give the argument for the symmetrization of $a\otimes c$ and $c\otimes a$. Write $A=d\Gamma({\rm Op}\,a)$, $C=d\Gamma({\rm Op}\,c)$, and use $m(A)$ for the mean and $A^\circ$ for the centered operator. In the commutator we obtain symmetrized products such as $A\,i[C,d\Gamma({\rm Op}\,b)]$, with the factor $\varepsilon$ canceled. For any such product $A D$, its centered pairing against a final centered density $F^\circ$ consists of
$$m(A)\langle D^\circ F^\circ\rangle+
 m(D)\langle A^\circ F^\circ\rangle+
 \langle A^\circ D^\circ F^\circ\rangle.$$
Take real parts and include both orders. Since $D/\varepsilon$ is the sum of a divided commutator, the first 2 terms give by Lemma \ref{free} exactly the 2 ways to differentiate the quadratic functional $\mathcal L_b$. The same expansion with prefactor $\varepsilon$ applies without a commutator to the quadratic functional $\tfrac12\int(K*\mu)\,d\mu$.

For example with $m_\mu(a)=\int a\,d\mu$ the functional for this kernel is
$$\mathcal L_b(\mu)=\tfrac12\left(m_\mu(a)m_\mu(\{b,c\})+m_\mu(c)m_\mu(\{b,a\})\right).$$
The first mean term in the pairing varies the bracket factor, and the second varies its multiplier. Both survive even though the perturbation contains the small factor $\varepsilon$.

For clarity the third centered moment of sums of one particle operators $a,d,f$ in that order is
$$ \operatorname{Tr}\big(\Pi a Q d Q f\Pi-\Pi a Q f\Pi d\Pi\big),\qquad Q=1-\Pi.$$
This follows by the fermionic contractions, or by applying the middle centered sum on the subspace with one particle and one hole. For bounded factors the absolute value is at most $2\|a\|\|d\|\|Q f\Pi\|_1$. It tends to zero for each fixed product since the undivided commutator is $O(\varepsilon)$ on smooth bounded symbols. In the momentum term the same argument uses the weighted trace bounds. Indeed transported momentum is momentum plus a bounded operator on each fixed weighted space, and its commutator with a smooth transported density is $O(\varepsilon)$ there by the matrix expansion. The occupied momenta at the initial time are bounded. This proves the assertion for the smooth products used here.

For the spatial kernel expand $V'$ in Fourier modes $m$. At fixed $m$ the coefficient of $M_r(X)M_{m-r}(Y)$, apart from the coefficient of $V'$, is a difference of 2 sawtooth coefficients at $r-m$ and $r$, up to sign. Since these are constant multiples of $1/j$ for $j\ne0$, its modulus is bounded by
$$C(1+|m|)^2/(1+|r|)^2.$$
The series converges absolutely and represents the continuous kernel, including its zero diagonal. For the third moments the trace bound gives summable domination. For the mean of an undivided commutator use
$$|\operatorname{Tr}\Pi[M_r,C]|\le\|[C,\Pi]\|_1$$
in the initial picture, transporting both operators and writing $C$ here for the one particle density test. The other covariance factor is bounded by the off-diagonal trace bound on the final reading.

There is one term for which absolute summability alone would be insufficient. The mean of a Fourier multiplication is of order $\varepsilon^{-1}$ and the other commutator costs $C\varepsilon |m-r|$. Let $\Pi_t$ be the freely evolved projection. Then
$$\sum_r|\varepsilon\,\operatorname{Tr}(\Pi_t M_r)|^2\le C.$$
Indeed point evaluation on its range has norm $O(\varepsilon^{-1/2})$ by the scaled Sobolev inequality and the uniform bound on $p\Pi_t$. Thus $\varepsilon\Pi_t(X,X)$ is bounded and we can use Parseval. More explicitly, after the coefficient bound the sum to estimate for $R\ge1$ is at most
$$C(1+|m|)^3\sum_{|r|>R}\frac{|\varepsilon\operatorname{Tr}(\Pi_t M_r)|}{1+|r|}
 \le C'(1+|m|)^3/\sqrt R$$
by Cauchy-Schwarz. This is where the squared mean estimate avoids a logarithmic loss. The argument with $r,m-r$ exchanged is identical upon reindexing. All powers of $m$ are absorbed by the smooth potential. Without a commutator the explicit $\varepsilon$ suffices. The estimates are uniform on the bounded time interval, so integration in $t$ is allowed.
\end{proof}

In applying the last lemma the differentials can always be computed by first cutting off the Fourier expansion. For smooth graph edges their densities and the momentum integrals of smooth tests are smooth in $X$. Convolution of the cutoffs with these functions, also after the one differentiation in the bracket, converges smoothly by rapid Fourier decay. Thus the limiting classical differentials are the ordinary ones. The same estimates apply to the exact freely transported test since the symbol estimates for $C$ in Lemma \ref{free} were proved for this operator.

\subsection*{The Hamiltonian of the occupied strip}

We give a classical description of the limits of the insertions. It concerns a first derivative only. In the strip calculation we keep only the constant term and the term linear in $\lambda$, using the rule $\lambda^2=0$. No convergence of a perturbation series in the thermodynamic limit is needed.

For a strip measure $\mu$ of mass $P\bar n$ use the notation
$$d\mu=\frac{dX\,dp}{2\pi}\mathbf1_{u-\pi\rho<p<u+\pi\rho},
 \qquad M=\int p\,d\mu=\int\rho u\,dX,\qquad
 L(X)=\int s(X-Y)\rho(Y)\,dY.$$
Here $u$ is the midpoint velocity and $L'=2(\rho-\bar n)$. The classical energy and the number reading corresponding to Theorem \ref{variation} and Proposition \ref{observable} are
$$\begin{aligned}
 \mathcal H_0&=\int(p^2/2+V)\,d\mu,\\
 \mathcal H_1&=\int(\dot\beta p+\dot V-2\bar n p^2)\,d\mu
        +2M^2/P-\int \rho L V'\,dX,\\
 \mathcal N_0(f)&=\int \rho f\,dX,\qquad
 \mathcal N_1(f)=-\int \rho L f'\,dX.
\end{aligned}$$
In fact $2\bar n/N=2\varepsilon/P$. Thus the pair part of the momentum correction has kernel $4pp'/P$ with the factor $1/2$ of Lemma \ref{pair}. The pair part of the spatial correction uses precisely the other kernel there.

For scalar functionals the bracket on the strip is obtained from the one particle bracket by
$$\{\mathcal F,\mathcal H\}(\mu)=\int\{d\mathcal F(\mu),d\mathcal H(\mu)\}\,d\mu.$$
A differential acts by integration against a perturbation of the measure. For instance the spatial pair term $-\int\rho L V'$ contributes $-L V'+s*(\rho V')$ to $d\mathcal H_1$, by oddness of $s$. In terms of the fields $\rho,u$ the Hamiltonian equations are
$$\partial_t\rho=-\partial_X\mathcal H_u,\qquad
 \partial_t u=-\partial_X\mathcal H_\rho,$$
where subscripts denote variational derivatives.

\begin{samepage}
\begin{lem}\label{strip}
The bracket gives these field equations as long as the edges are graphs. If $b$ represents a differential and $b_\pm$ are its values at $u\pm\pi\rho$, the corresponding field tests are
$$x_1=(b_++b_-)/2,\qquad x_2=(b_+-b_-)/(2\pi)$$
against $\delta\rho,\delta u$ respectively.
\end{lem}
\end{samepage}

\begin{proof}
Vary the endpoints in the integral to obtain the 2 tests. For $k=d\mathcal H$ the equations for the endpoints $p_\pm$ are $\partial_t p_\pm=-\partial_X[k(X,p_\pm(X))]$, where the derivative is total. Indeed the Hamiltonian velocity in phase space is $(k_p,-k_X)$, or equivalently integrate the bracket against a test over the strip and keep the boundary terms. Taking the sum and difference proves the formulas. Mass and circulation are fixed, so constants in the field tests are immaterial.
\end{proof}

We describe explicitly the classical quantity to be differentiated. Start with the initial strip, evolve by $\mathcal H_0+\lambda\mathcal H_1$ to the reading time $t_1$, evaluate $\mathcal N_0+\lambda\mathcal N_1$, and take the differential with respect to the initial strip. Write $b_0+\lambda b_1$ for this last differential, read on both initial edges. The starting strip uses $\beta(0)$, since the change of boost is included in $\mathcal H_1$. These operations to first order amount to free transport and linear equations along the free solution.

\begin{samepage}
\begin{thm}\label{stripcov}
For a smooth real final density test, in the graph regime of Lemma \ref{strip}, the microscopic variance at $\lambda=0$ and its right derivative tend respectively to
$$\mathcal C(b_0,b_0),\qquad 2\mathcal C(b_0,b_1)$$
as $\varepsilon\downarrow0$ with $P$ and $\bar n$ fixed. Here the arguments of $\mathcal C$ are already on the initial edges.
\end{thm}
\end{samepage}

\begin{proof}
Write $\Phi_{s,t}$ for free transport of measures from $s$ to $t$, and $b(t)$ for the final multiplication $f$ pulled back to $t$. Thus for initial measure $\nu$ the unperturbed reading is $\int b(t_0)\,d\nu$. To first order the correction to this reading is
$$\mathcal N_1(f)(\Phi_{t_0,t_1}\nu)
 +\int_{t_0}^{t_1}\int \{b(t),d\mathcal H_1(t,\mu)\}\,d\mu\,dt,
 \qquad \mu=\Phi_{t_0,t}\nu.$$
Indeed differentiate the pairing of the freely transported test with the perturbed measure in time. Its free terms cancel. Differentiating this formula in $\nu$ gives $b_1$. The smooth graph hypothesis on a compact time interval is stable under sufficiently small smooth variations of the initial edges, by the inverse function theorem on the transported graphs.

On the quantum side Theorem \ref{variation} and Duhamel's formula give the observable correction at $t_1$ and the time integral of the commutator with $B(t)$ multiplied by $i/\varepsilon$. In the variance the insertion occurs in both positions, with real part and centering. The unperturbed covariance is given by Lemma \ref{free}. For the insertion from a one particle term the same lemma gives the differential of the linear functional in the time integral. For the pair terms Lemma \ref{pair} gives the differential of the quadratic functional there, and for the final correction it gives the differential of $\mathcal N_1$. All differentials are pulled back to the initial edges by the free flow, exactly as in the classical calculation. This proves the assertion.
\end{proof}

A feature of this argument is that it differentiates the centered second moment directly. Keeping only the change in mean force would discard the term in which the perturbation of the strip changes the force seen by the test.

\section{The first variation of the sonic variance}

The fields $\rho,u$ in the strip calculation use displaced particle positions. We now pass to the physical variables. Set
$$n=\rho+\lambda(\rho L)',\qquad
 v=u+\lambda\left(Lu'-2\bar n u+2M/P+\dot\beta\right).$$
For instance $\int nf=\mathcal N_0(f)+\lambda\mathcal N_1(f)$ to this order. The velocity formula is forced by the canonical change of density, up to a change in the circulation.

\begin{samepage}
\begin{prop}\label{change}
The change of fields preserves the bracket to first order. Under this change
$$\int\left(nv^2/2+e_g(n)+n V_\lambda\right)\,dX
       =\mathcal H_0+\lambda\mathcal H_1+O(\lambda^2)$$
as a functional of smooth strips with fixed mass.
\end{prop}
\end{samepage}

\begin{proof}
Use the generator $\mathcal F=-\int\rho u L\,dX$. Its derivative in $u$ is $-\rho L$. By oddness of $s$ its derivative in $\rho$ is $-uL+s*(\rho u)$. Applying $-\partial_X$ in the 2 field equations gives precisely the displayed change, except for $\dot\beta$. The flow of this generator preserves the constant field bracket to first order by symmetry of its second variation. Adding a constant to the velocity preserves that bracket as well.

The kinetic energy variation is
$$\int\left(\tfrac12u^2(\rho L)'+\rho u(Lu'-2\bar n u+2M/P+\dot\beta)\right)
 =-2\bar n\int\rho u^2+2M^2/P+\dot\beta M.$$
For the internal energy, changing density gives
$$\int e_\infty'(\rho)(\rho L)'=\int(\rho e_\infty'(\rho)-e_\infty(\rho))L'
 =4\int e_\infty(\rho)(\rho-\bar n).$$
The explicit derivative in Proposition \ref{charge} cancels the term $4\int\rho e_\infty(\rho)$, leaving $-4\bar n\int e_\infty(\rho)$. These terms combine using $\int p^2\,d\mu=\int(\rho u^2+2e_\infty(\rho))$. Finally the potential contributes $\int\rho(\dot V-L V')$. This proves the formula.
\end{proof}

This identity holds for varying strips. Consequently its first and second variations give the evolution of the background and of its fluctuations to the same order. More explicitly, on composing a solution of the strip equations with this time independent canonical change, its time derivative is the physical Hamiltonian vector field modulo $\lambda^2$. The same identity differentiated in smooth initial data gives the linearized equation. Only the equations at zero and their first derivatives are used, so uniqueness follows by the ordinary transport equations along the free edges. For the physical Euler solution, smooth dependence up to the fixed time also follows by the characteristic equations for the 2 Riemann invariants $v\pm\int^n c(r)\,dr/r$. On a smooth interval with positive separation, differentiation gives linear transport equations with bounded coefficients. Applying the same estimates to differences and then difference quotients gives the parameter derivatives. In the preparations of Proposition \ref{prepare} the background itself is explicit.

\begin{samepage}
\begin{thm}\label{micresult}
Let the boosted uniform sea evolve in the smooth periodic potential of Theorem \ref{variation}. Assume the free edges stay smooth graphs separated by a positive distance up to the fixed observation time. For a smooth density test let $\mathcal V_\varepsilon(\lambda)$ be its microscopic variance and $C^P(\lambda)$ the variance from backward acoustic transport with initial $V_+^P+V_-^P$. Then
$$\lim_{\varepsilon\downarrow0}
 (\mathcal V_\varepsilon(0),\partial_\lambda\mathcal V_\varepsilon(0+))
   =(C^P(0),\partial_\lambda C^P(0+))$$
with $N\varepsilon/P=\bar n$ fixed and $N$ odd.
\end{thm}
\end{samepage}

\begin{proof}
Proposition \ref{change} identifies the physical reading and evolution in Theorem \ref{stripcov}. It remains to compare their initial metrics, since changing a Hamiltonian alone does not determine the variance.

At the uniform initial strip $\rho=\bar n$, $u=\beta$, the change sends the means to $\bar n,\beta+\lambda\dot\beta$. For perturbations of zero mean in both fields it gives
$$\delta n=(1+2\bar n \lambda)\delta\rho,\qquad
 \delta v=(1-2\bar n \lambda)\delta u$$
to first order, since $\delta M=0$. Thus for the physical tests $x_1,x_2$ transported to the starting time, the 2 edge tests of Lemma \ref{strip} are
$$(1+2\bar n \lambda)x_1\ \pm\ \pi(1-2\bar n \lambda)x_2.$$
By Proposition \ref{charge} these are precisely $\sqrt{2\pi}\,a,\sqrt{2\pi}\,b$ modulo $\lambda^2$, up to constants. The factor $2\pi$ in the period norms now gives the result by Theorem \ref{stripcov}. For complex density tests add the 2 real variances.
\end{proof}

In particular the first variation includes the change of the initial ground state, the change in the force, the propagation of the fluctuation and the final displacement of the reading. No hypothesis about the many body stress at positive $\lambda$ enters Theorem \ref{micresult}.

\subsection*{From the ring to the line}

We return to a smooth density profile with simple crossing at zero, constant outside a compact set. Keep this function fixed in the strong coupling expansion and choose $v=-n_hc_h/n$. We use the preparations of Proposition \ref{prepare} with the boost equal to the initial velocity. The free graph hypothesis in Theorem \ref{micresult} holds for each such preparation, including its return on the far left. Indeed at $\lambda=0$ the equations for $v\pm\pi n$ are the 2 forced Burgers equations with force $-V'$. The constructed smooth solution therefore gives the transported edges by uniqueness of the characteristics. Their separation is $2\pi n>0$.

For fixed hold time and smooth compact test we may take $P\to\infty$ in the acoustic result and its first derivative. The speeds are bounded and the backward solutions stay on a common compact interval for large $P$. The ramp converges smoothly there along with its parameter derivative. The ordinary finite time transport estimates give convergence of the tests in each smooth norm. The period sums converge by Riemann summation, also in the differentiated pairings. At fixed finite coupling this reasoning applies to the acoustic problem. At $\lambda=0$ Theorem \ref{micresult} also gives the microscopic value and derivative in this order.

\subsection*{Taking a derivative before waiting}

The derivative of the long time calculation requires care. For instance the slow compression factor $e^{GT}$ has derivative $T\dot G e^{GT}$. This term cannot be bounded as $T\to\infty$ in physical coordinates. We separate it by a dilation before differentiating the variance.

Use a dot again for the derivative at $\lambda=0$. Let $a_\lambda,b_\lambda$ be smooth compact tests depending smoothly on $\lambda$ with common compact support, and use $S_\lambda,U_\lambda$ here for the spatial coordinates, not the evolution. At zero set
$$A_0=a_0\circ S_0^{-1},\qquad B_0=b_0\circ U_0^{-1}.$$
Define
$$\begin{aligned}
 A_1(Y)&=\left.\partial_\lambda(a_\lambda\circ S_\lambda^{-1})(Y)\right|_0+
   P_w^{(1)}(\infty,G_0^{-1}\log|Y|),\\
 B_1(Y)&=\left.\partial_\lambda(b_\lambda\circ U_\lambda^{-1})(Y)\right|_0+
   P_z^{(1)}(\infty,-Y).
\end{aligned}$$
Here $G_0$ is the slope at $\lambda=0$, and $P_r^{(1)}$ is the integral defining $P_r$ with $C$ replaced by $-r_0\dot l$, using the unperturbed paths and the free opposite wave. In particular these integrals use $\dot l=2n'$. The estimates of Lemma \ref{profile} apply to them directly by the free local energy bound. Write $V_\pm(a,b)$ for the polarized forms.

\begin{samepage}
\begin{prop}\label{wait}
With $C_T$ computed after smooth formation, we have
$$\lim_{T\to\infty}\left.\partial_\lambda C_T(a_\lambda,b_\lambda)\right|_{0+}
 =2\,{\rm Re}\big(V_+(A_1,A_0)+V_-(B_1,B_0)\big).$$
The derivative at each $T$ holds the elapsed macroscopic time fixed and includes the variation of the stationary velocities.
\end{prop}
\end{samepage}

\begin{proof}
At $\lambda=0$ all off-diagonal coefficients vanish, both on the stationary part and during the ramp. For every fixed $T$ differentiate by variation of constants. The answer splits into a free change of coordinates, one insertion on the stationary part and one insertion on the ramp. No derivative of the paths or of the opposite wave is needed in the inserted terms since their coefficients vanish at zero.

First keep only the uncoupled transports. For the slow branch the test at the start has the form
$$F_\lambda(e^{G_\lambda T}D_\lambda(X)),\qquad F_\lambda=a_\lambda\circ S_\lambda^{-1},\quad D_\lambda=S_\lambda\circ\Psi_\lambda,$$
where $\Psi_\lambda$ is the uncoupled ramp map. Let $X_\lambda$ be the zero of $D_\lambda$. In the variance make the change $X=X_\lambda+e^{-G_\lambda T}Y/D_\lambda'(X_\lambda)$. Translation and positive dilation preserve $V_+$. On the resulting common compact support the new inner argument is $Y+O(e^{-G_\lambda T})$ in $C^1$, with derivative in $\lambda$ of the error $O((1+T)e^{-G_\lambda T})$. These estimates follow by Taylor's formula with smooth uniform bounds at the zero. This proves convergence of the free term including its first derivative. For the fast branch the packet is eventually in the uniform lead for the entire ramp, uniformly for small $\lambda$. The affine transformation there preserves $V_-$ exactly.

The stationary insertion is given at $T$ by $P_r^{(1)}(T,y_r(X)+T)$ in the zero parameter coordinates. Its subsequent transport through the ramp is uncoupled. Use Lemmas \ref{profile} and \ref{pull} to replace its profile by the limiting one and then by a compact smooth approximant in the traveling coordinate. These errors are uniformly small in the paired seminorms, without any differentiated scale factor. The same translation and dilation as for the free terms give the claimed mixed pairings.

Finally, the insertion on the ramp is a map bounded from $L^2$ to $H^1$ by the proof of Lemma \ref{ramp}, with the differentiated off-diagonal coefficients and free waves. The slow input has $L^2$ norm $O(e^{-G_0T/2})$. The fast input encounters no coupling in the right lead. This proves the assertion.
\end{proof}

We can now compare the exact first variation with the derivative predicted solely from the value of the sound speed at the crossing.

\begin{samepage}
\begin{thm}\label{main}
Fix a real smooth compact envelope $\chi$ equal to one near zero. For the microscopic variance of $\chi\varphi_d$ with the preparations of Proposition \ref{prepare},
$$\lim_{d\downarrow0}\lim_{T\to\infty}\lim_{P\to\infty}
 \lim_{\substack{\varepsilon\downarrow0\\N\varepsilon/P=n_R}}
 \left(\mathcal V_{\varepsilon,P,T,d}(0),\,
 \partial_\lambda\mathcal V_{\varepsilon,P,T,d}(0+)\right)
 =\left(\frac14,n_h\right)$$
along odd particle numbers. Already after the 2 size limits the errors in both entries are $O(d)$ uniformly for $T\ge0$.
\end{thm}
\end{samepage}

\begin{proof}
Use Theorem \ref{micresult} and the large circle argument above. Theorems \ref{formation} and \ref{uniform} give convergence in $T$ and the uniform estimate for the first entry. Proposition \ref{wait} gives convergence in $T$ for the second entry. We estimate the derivative before taking this last limit.

Put $f_\lambda=q\chi\varphi_d/\sqrt2$. Split the derivative as in Proposition \ref{wait}. The first order insertions on the hold and ramp cost $O(\sqrt d)$ in $H^{1/2}$ for the slow test and in $H^1$ for the fast one, uniformly in $T$. Indeed apply Lemma \ref{profile} with the free opposite wave and $\dot l$ in place of $l$, then Lemmas \ref{pull} and \ref{ramp} as in Theorem \ref{uniform}. The free slow test has positive Fourier energy $O(d)$. Its pairing with the slow insertion is therefore $O(d)$. Pair the fast insertion against the free fast test by moving a full derivative to the insertion. This also costs $O(d)$ since the free fast test has $L^2$ norm $O(\sqrt d)$.

It remains to differentiate the uncoupled terms. Let $Y$ send the position at observation to the initial position along either backward characteristic. The free test is $f_\lambda\circ Y^{-1}$. We may replace $Y$ by $(Y-Y(0))/Y'(0)$, since this does not change either Fourier form. On a fixed compact interval containing the support of $\chi$ in its interior, the normalized maps are uniformly smooth and their spatial derivatives are bounded below by a positive constant. Their first parameter derivatives are uniformly bounded in every fixed smooth norm.

Indeed for the slow branch the normalized map is
$$\frac{H_\lambda(\delta S_\lambda(X))-H_\lambda(0)}{\delta H_\lambda'(0)},
 \qquad H_\lambda=\Psi_\lambda^{-1}\circ S_\lambda^{-1},\qquad \delta=e^{-G_\lambda T}.$$
This quotient extends smoothly to $\delta=0$, and $T\delta$ is bounded. For the fast branch the initial position for all large $T$ is an increasing affine function of $U_\lambda(X)$, since the wave traverses the ramp in the uniform lead. Bounded times follow by smooth dependence.

For the normalized maps the difference kernel of Lemma \ref{kernel} minus $(X-Z)^{-2}$ and its first parameter derivative are uniformly bounded on the compact square by the midpoint expansion. The integral of the new kernel over $Z$ outside the interval $[a,b]$ is
$$Y'(X)\left(\frac1{Y(X)-Y(a)}+\frac1{Y(b)-Y(X)}\right)$$
for $X$ in the support of $\chi$, so this tail and its derivative are bounded too. Thus the change in the squared seminorm and its derivative are $O(d)$ by $\|f_\lambda\|_2+\|\partial_\lambda f_\lambda\|_2=O(\sqrt d)$. The signed form is unchanged. Up to these errors the sum of the 2 free terms is just $[f_\lambda]^2$.

Finally $V_+(f_\lambda)$ and $V_+(\partial_\lambda f_\lambda)$ are $O(d)$ by the multiplier estimate of Theorem \ref{sharp}. Hence the derivative of $[f_\lambda]^2=2V_+(f_\lambda)-D(f_\lambda)$ comes from $-D(f_\lambda)$ up to $O(d)$. The even kernel calculation there applies also to the differentiated multiplier. Proposition \ref{charge} gives the derivative $n_h$ of $\pi q_h^2/4$ at zero, as required.
\end{proof}

The coefficient $n_h$ involves neither the shape of the barrier nor the speed at which it was raised. The result uses one fixed compact envelope in the actual experiment. The noncompact profile enters only in evaluating the limiting number.

\section{The variance on a ring and in a guide}\label{guide}

We first check the contact derivative on a finite ring. We then compare the variance in a guide at finite coupling for a smooth ramp and for an instantaneous preparation of the same flow.

\subsection*{A finite ring identity}

With $L=P/\varepsilon$ the physical circumference let $A_r=\sum_j e^{2\pi i r x_j/L}$ and use the uniform sea. A single Fourier mode gives a check without semiclassical calculus.

\begin{samepage}
\begin{prop}\label{ring}
For $1\le r\le N$ the ground state variance has derivative
$$\left.\partial_\lambda{\rm Var}\,A_r\right|_{0+}
 =\frac{4r}{L}\left(N-\sum_{j=1-r}^{r-1}\frac{r-|j|}{N+j}\right).$$
For $r\le N/2$ this is $4\bar n r(1+O(r^2/N^2))$ uniformly.
\end{prop}
\end{samepage}

\begin{proof}
At the initial time the derivative of any smooth density expectation is minus the expectation of the directional derivative by $\sum W_j\partial_{x_j}$, by Theorem \ref{variation}. The Fourier series of $s$ gives
$$\sum_j W_j\partial_{x_j} A_r=\frac{2r}{L}
       \sum_{m\ne0}\frac{A_{r+m} A_{-m}}m,$$
with Abel summation. The series of $s$ is bounded under Abel averaging and takes the midpoint value zero on the diagonal. Thus it can be used in the expectations.

For $a+b+c=0$ with all indices nonzero the free sea satisfies
$$\langle A_a A_b A_c\rangle
 =N-\sum_{j\in(a,b,c)}(N-|j|)_+
        +2(N-\max(|a|,|b|,|c|))_+,$$
counting repetitions. Indeed expand the centered third trace in Lemma \ref{pair} with the Fourier shifts. The single projection counts $N$ modes. The 3 terms with 2 projections count the intersections of the occupied interval with one translate. In each of the 2 triple intersections the span of the translations is the largest absolute index. The second moment is $\min(r,N)$ by a single crossing count.

In the series paired with $A_{-r}$, the index $m=-r$ contributes $-N$ before the factor $2r/L$, and $-r<m<0$ gives zero. Pair $m>0$ with $-r-m$. Their common moment is
$$(m+r-N)_+-(m-N)_+=\sum_{k=N-r+1}^N\mathbf1_{m\ge k}.$$
The coefficients add to $1/m-1/(m+r)$. The paired sum is absolutely convergent and has the Abel limit, since the unmatched change of Abel factors is bounded by $N(1-t^r)\sum_{m>0}t^m/m$ as $t\uparrow1$. The sum from $m=k$ is $\sum_{j=k}^{k+r-1}1/j$. Count repetitions and differentiate both factors with the minus sign. This gives the formula and its estimate.
\end{proof}

For $N=3$ and $\bar n=1$ the slopes at $r=1,2,3$ are $32/9,38/9,-14/5$. The change of sign at the last mode is lost in the small momentum approximation. In \texttt{ring.py} we independently integrate the squared Bethe wave on the ordered triangle with the first particle fixed at zero. The roots are $-p,0,p$ with $3p+2\arctan(\lambda p)+2\arctan(2\lambda p)=2\pi$. For each permutation of the roots multiply its signed plane wave by $\prod_{i<j}(1+i\lambda(p_j-p_i))$ in that order. The contact equations follow by pairing adjacent permutations. A 5 point right derivative with steps $0.0002,0.0001$ and respective Gauss orders $36,56$ agrees with all 3 slopes within $2\cdot10^{-10}$.

\subsection*{A guide at finite coupling}

To isolate the hold, one can replace the smooth ramp by an explicit initial covariance. The bare expression $V_+(a)+V_-(b)$ needs a correction when $q$ is not constant. Indeed for a pair of conjugate tests the required difference of their variances is the canonical form
$$\int \left(\bar x_1(-i\partial_X)x_2+\bar x_2(-i\partial_X)x_1\right)
 =D(a)-D(b)+2\int l\,{\rm Im}(\bar b a).$$
This follows by substitution. The form is conserved by the test equations by integration by parts. At the start of a smooth ramp it is just the difference for the uniform covariance. For a comparison on the stationary guide itself put
$$C_*(a,b)=V_+(a)+V_-(b)+\tfrac12\int |l|\,|a+i\,{\rm sign}(l)b|^2.$$
This positive form has precisely the required difference under conjugation. The added term tends to zero on $S_T F$ by Theorem \ref{energy}, first on compact data and then by uniform boundedness. The proof of Theorem \ref{formation} with the ramp omitted therefore gives the same limit for $C_*(S_T F)$.

Take $n_h=1$, $g=10$ and $n=1+0.2\tanh X$ up to $|X|=10$, flattened smoothly to $0.8,1.2$ at $|X|=11$. We use $v=-c_h/n$. In physical units this means $mg_{\rm phys}/(\hbar^2 n_{h,{\rm phys}})=10$. The choice fixes the dimensionless coupling in a rubidium tube. The dressed charge calculation gives
$$c_h=2.24079931,\qquad G=0.77470217,\qquad
 \frac{\pi q_h^2}{4}=0.35049911.$$
The first order value is $0.35$. Even here the next term $0.01$ taken alone would worsen the approximation. The first order result provides no accuracy guarantee at this coupling.

We use $f=\chi\varphi_d$ with $\chi=\exp(1-1/(1-(X/3)^2))$ for $|X|<3$ and zero otherwise. The proof of Theorem \ref{sharp} also applies to this envelope since $\chi(0)=1$ and $\chi'(0)=0$. With $a=b=qf/\sqrt2$ we obtain the following values of $C_*(S_T(a,b))$.
$$\begin{array}{c|rrrr}
 GT&d=0.4&d=0.2&d=0.1&d=0.05\\[2pt]\hline\noalign{\vskip2pt}
 0&0.352709&0.352773&0.351993&0.351345\\
 0.5&0.349289&0.350856&0.350936&0.350774\\
 1&0.347797&0.350238&0.350662&0.350646
\end{array}$$
The program \texttt{hold.py} uses centered differences of orders $20,24$ with $240,320$ points per unit, Chebyshev propagation, and integration of the discrete Fourier sum on each half of the Nyquist interval. We check the signed form including its mixed term. The changes between the 2 grids are below $10^{-9}$ and the fine grid error in the conserved form is below $10^{-9}$. The table tests the propagation and Fourier normalization at moderate times. It gives no microscopic error estimate.

\subsection*{Following the formation}

We now start with the cold uniform gas of density $1.2$ and form the guide in one unit of time. For this calculation we flatten the same $\tanh$ profile between $|X|=6$ and $7$. Write $n_*$ for this final profile. For $0\le u\le1$ use
$$\begin{aligned}
 \theta(u)&=u^4(35-84u+70u^2-20u^3),\\
 n(u,X)&=1.2+\theta(u)(n_*(X)-1.2),\\
 j(u,X)&=-c_h+\theta'(u)\int_X^\infty(n_*(Y)-1.2)\,dY.
\end{aligned}$$
Here $u=t+1$ during formation. The numerical switch is $C^3$ when extended by constants. The current is the local large ring limit in Proposition \ref{prepare}. Only the region reached by the characteristics enters the calculation.

With the same envelope the estimates of $C_T(f,f)$, now with $f=q\chi\varphi_d/\sqrt2$, are
$$\begin{array}{c|rrrrr}
 GT&d=0.4&d=0.2&d=0.1&d=0.05&d=0.025\\[2pt]\hline\noalign{\vskip2pt}
 0&0.34785&0.34985&0.35037&0.35048&0.35050\\
 2&0.34590&0.34941&0.35028&0.35046&0.35050\\
 4&0.34581&0.34938&0.35027&0.35046&0.35050
\end{array}$$
The program \texttt{ramp.py} follows the 2 families of characteristics separately, using cubic splines to evaluate the opposite wave. We increase the number of initial positions per family from $1500$ to $3000$ and halve the time step from $0.01$ to $0.005$. We use a Fourier sum of period $64$ with $2^{20}$ points. The last digits describe this discretization. In particular refinement of the characteristics alone does not control the replacement of the line by a period.

At $GT=0$ and $d=0.05$ the difference from the sharp value is about $-0.00002$, compared with $+0.00085$ for the comparison covariance. The local term added in $C_*$ is already of order $d$. The smaller error is consistent with the cancellation proved for smooth ramps in Proposition \ref{boundedwait}. The table gives no rate uniform in the waiting time.

\subsection*{A preparation with the wrong variance}

The first variation agrees with the cold prediction. How much does that agreement tell us about positive $\lambda$? There is a simple way to put a uniform gas into the prescribed density and velocity profile at one instant. It explains a difficulty already at the next order.

On the ring of Proposition \ref{prepare} start with the uniform sea at density $n_R$ and the same coupling. Make the increasing change of position
$$Y=F(X),\qquad F'=n_*/n_R,\qquad F(0)=0.$$
It has degree one. Pull the wave function back with the square root of the product Jacobian. Give it the velocity $v$ by a one particle phase of derivative $(v-\beta)/\varepsilon$ in $X$, where $\beta$ is the mean velocity. This is a periodic phase. The prepared wave function is in the many body form domain. It need not satisfy the operator contact condition of a stationary eigenfunction.

The density and current means are exactly $n_*,n_*v$ in physical units. Under the unitary change the centered test becomes
$$N_\ell(x_1\circ F^{-1})+J_\ell^0((x_2/n_R)\circ F^{-1}),$$
where $J_\ell^0$ uses the momentum without the boost in the original uniform gas. Indeed the symmetrized current changes by the factor $F'$ and the phase adds the velocity times the density. The factor $F'$ cancels $n_*$ in the denominator of the velocity test.

Put $\theta=\log(q/q_R)$ and use the line profile on the part probed by the test. The uniform covariance of \cite{VIII} gives the initial form
$$C_{\rm inst}(a,b)=
 V_+\big((a\cosh\theta-b\sinh\theta)\circ F^{-1}\big)
 +V_-\big((b\cosh\theta-a\sinh\theta)\circ F^{-1}\big).$$
This is an equal time microscopic preparation. We now evolve its covariance by the acoustic equations only.

\begin{samepage}
\begin{prop}\label{sudden}
Let $\theta_0=\log(q_h/q_R)$. The limit of $C_{\rm inst}(S_T(a,b))$ as $T\to\infty$ is
$$\cosh^2\theta_0\,V_+(A)+\sinh^2\theta_0\,V_-(A)+V_-(B).$$
It is stationary under the acoustic evolution and cold on fast tests in the right lead. Its compressed density variance is
$$\frac{\pi q_h^2}{4}(1+\sinh^2\theta_0),$$
with relative excess $4(n_R-n_h)^2/g^2+O(g^{-3})$ at large coupling.
\end{prop}
\end{samepage}

\begin{proof}
Use the compact profile approximations in Theorem \ref{formation}. The fast packet sees $\theta=0$ and an affine $F$. For the slow packet, translation and rescaling freeze $\theta$ at zero and reduce $F$ to its positive derivative there. The mixed pairing in the second term vanishes. For compact profiles the supports separate, so the local signed pairing vanishes and the difference kernel pairing tends to zero by the inverse square of their distance and bounded $L^1$ norms. The approximation errors are uniform since $F$ is bi-Lipschitz and the multipliers are smooth and bounded with bounded derivatives. Invariance follows by shifting $T$.

For the density probe the estimates of Theorem \ref{sharp} give $V_+(A)\to0$ and $V_-(A),V_-(B)\to\pi q_h^2/4$. Finally $\theta_0=2(n_h-n_R)/g+O(g^{-2})$ by Proposition \ref{charge}.
\end{proof}

For the guide with $n_R=1.2$ and $n_h=1$ the relative excess begins with $0.16/g^2$. Both preparations have the same leading term and first derivative. The extra variance in the second preparation is carried by the slow wave. Cold data imposed far to the right on the fast wave cannot remove it.

\section{Probe widths and preparation in a rubidium tube}

The excess in Proposition \ref{sudden} is a relative variance. To compare it with a measurement we also need the number of atoms in the probe. We use the nominal $^{87}{\rm Rb}$ calibration of Table 3 of \cite{VI} at transverse frequency $42$ kHz. We retain its leading one-dimensional coupling. Thus
$$v_g=g_{\rm phys}/\hbar=2.79727\ {\rm mm/s},\qquad
 \ell_g=\hbar/(m v_g)=0.26123\ \mu{\rm m}.$$
Vary the density with the same transverse trap. In units of the sonic density, $\gamma_h=mg_{\rm phys}/(\hbar^2 n_{h,{\rm phys}})$ plays the role of $g$ in the preceding calculation at $n_h=1$. If $c(1)$ denotes the corresponding dimensionless speed, then $n_{h,{\rm phys}}=1/(\gamma_h\ell_g)$ and $c_{h,{\rm phys}}=v_g c(1)/\gamma_h$. The acoustic sharp value in physical units is $\pi\hbar n_{h,{\rm phys}}/(4m c_{h,{\rm phys}})$.

Keep $n_R/n_h=1.2$. Write $\Delta=\sinh^2\theta_0$ for the relative excess from the instantaneous preparation. For a length $W$ per unit of $X$, the core width $dW$ contains $n_{h,{\rm phys}}dW$ mean spacings at the sonic point. The last column gives the $W$ needed for $20$ spacings when $d=0.05$. This is a choice of scale for comparison, with no error estimate attached to the number $20$.
$$\begin{array}{c|cc|ccc|r}
 \gamma_h & n_h\ (\mu{\rm m}^{-1})&c_h\ ({\rm mm/s})&
 {\rm Sharp}&1/4+1/\gamma_h&10^3\Delta&W\ (\mu{\rm m})\\[2pt]\hline\noalign{\vskip2pt}
 1.7254&2.2186&1.8944&0.67215&0.82958&1.594&180\\
 5&0.7656&1.0046&0.43740&0.45000&1.146&522\\
 10&0.3828&0.6268&0.35050&0.35000&0.675&1045\\
 20&0.1914&0.3649&0.30107&0.30000&0.275&2090\\
 50&0.0766&0.1626&0.27030&0.27000&0.057&5225
\end{array}$$
These are model calculations from \texttt{tube.py}. For instance at $\gamma_h=10$ a guide with $W=100$ micrometers gives only $1.91$ spacings in the core. Resolving the preparation excess is a different problem from distinguishing the gas from the impenetrable limit. In this example the latter changes the variance by about $0.10$, whereas the former changes it by about $0.00024$. The estimate $O(d)$ alone cannot resolve this smaller effect at $d=0.05$.

\subsection*{Correcting the preparation at positive coupling}

Can the defect in the preceding example be removed at the level of actual initial wave functions? We give a construction using the uniform microscopic variance in \cite{VIII}. Only density measurements are needed to change the weight of the wave function. We take first the macroscopic limit of the uniform gas with $P\to\infty$ and then a limit in the number of measurements.

On the uniform ground state $\Omega$ before the position and phase change write $X_\ell(f)$ for centered density and $Y_\ell(k)$ for the centered current divided by $n_R$. For real tests use
$$C(f,f)=\frac{q_R^2}2[f]^2,\qquad
 \widehat{\mathcal H k}(\xi)=-i\,{\rm sign}(\xi)\widehat k(\xi).$$
Thus $\mathcal H$ is the Hilbert transform. For the unboosted gas the uniform result, Corollary 9.9 of \cite{VIII}, gives
$$\lim\|X_\ell(f)\Omega\|^2=C(f,f),\qquad
 Y_\ell(k)\Omega\simeq i q_R^{-2}X_\ell(\mathcal H k)\Omega.$$
The second assertion means approximation in norm in the limit. Precisely one replaces $\mathcal H k$ by a fixed smooth compact test with arbitrarily small error in $[\,\cdot\,]$, then takes the upper limit of the error norm. This follows by the positive and negative frequency multipliers of the current in the uniform result.

\begin{samepage}
\begin{lem}\label{gaussian}
At fixed finite coupling the joint law of any finite family of real smooth compact density fluctuations in the uniform sea tends to a centered Gaussian with covariance $C$. Their squared norms as random variables are uniformly integrable along this limit.
\end{lem}
\end{samepage}

\begin{proof}
It suffices to treat a real linear combination $X_\ell(f)$. Write $\phi_\ell(t)=\langle e^{itX_\ell(f)}\rangle$. For fixed $k$ the commutator with $Y_\ell(k)$ has expectation
$$\frac{t\varepsilon}{n_R}
 \left\langle\sum_j(k f')(X_j)e^{itX_\ell(f)}\right\rangle
 =t\int k f'\,\phi_\ell(t)+o(1)$$
uniformly on compact $t$ intervals, by the density variance bound. Moving $Y_\ell(k)$ to the initial vector in each order and using the norm approximation gives the same expectation to arbitrary accuracy as
$$-2i q_R^{-2}\langle X_\ell(\mathcal H k)e^{itX_\ell(f)}\rangle$$
with the approximation convention just stated. Choose $k$ with $\mathcal H k$ arbitrarily close to $f$ in the seminorm, using density and $\mathcal H^2=-1$. Since $\int k f'=2q_R^{-2} C(\mathcal H k,f)$, the result is
$$\phi_\ell'(t)+t C(f,f)\phi_\ell(t)\longrightarrow0$$
uniformly on compact intervals. Integration proves the Gaussian limit. Convergence of second moments to those of this law gives the uniform integrability by truncation.
\end{proof}

Choose a bounded open interval $I$ about $Y=F(0)=0$ in the original uniform coordinate. In the real completion for $C$ let $P_m$ project onto the first $m$ members of a smooth compact orthonormal basis for the closed span of tests supported in $I$. One obtains such a basis by Gram-Schmidt. Denote the members by $e_j$. Set
$$r=q_h/q_R,\qquad
 W_m=\exp\left(-\frac{r^{-2}-1}4\sum_{j=1}^m X_\ell(e_j)^2\right).$$
We take $r\le1$, in particular the increasing guide at large finite coupling by Proposition \ref{charge}. First replace $\Omega$ by $W_m\Omega/\|W_m\Omega\|$. Then apply the position and phase change used for the instantaneous preparation.

\begin{samepage}
\begin{thm}\label{correct}
The modified microscopic preparations give, after the stated limits and subsequent acoustic propagation for $T\to\infty$, precisely the stationary covariance of Theorem \ref{formation}. For fixed $m$ the increase in total energy above the ground state before the position and phase change is $O_m(\ell^{-1})$. The macroscopic initial density and current means are unchanged.
\end{thm}
\end{samepage}

\begin{proof}
Put $S_m=1+(r^2-1)P_m$ on the density space. By Lemma \ref{gaussian}, weighting the probability by the normalized square of $W_m$ gives limiting covariance $C(S_m f,f)$ for real densities. Indeed the variances of the first $m$ Gaussian coordinates change from one to $r^2$, and the orthogonal variables are unaffected. Boundedness of the weight and uniform integrability justify the second moments. The limiting normalization is positive at each fixed $m$.

For the current we have, in the same norm approximation sense,
$$Y_\ell(k)W_m\Omega\simeq i q_R^{-2} W_m X_\ell(S_m^{-1}\mathcal H k)\Omega.$$
In fact the derivative of the multiplier contributes
$$-i\sum_{j=1}^m(\partial_j W_m)\int k e_j',$$
acting on $\Omega$, up to vanishing norm. This follows from the current product rule as in the commutator proof, since each $\partial_j W_m$ is bounded and the empirical integrals converge in squared mean. Use $\int k e_j'=2 q_R^{-2}C(\mathcal H k,e_j)$ to obtain the inverse factor. It follows that the limiting squared norm for $X_\ell(f)+Y_\ell(k)$, now allowing complex tests, is
$$\left\|S_m^{1/2} f+i q_R^{-2} S_m^{-1/2}\mathcal H k\right\|_C^2,$$
with the complexified covariance norm. Centering in the new state gives the same answer because the limiting first moments vanish. For the energy use the ground state equation in form sense. The increase is
$$\frac{\langle\sum_i|\partial_{x_i} W_m|^2\rangle}
 {2\langle W_m^2\rangle}=O_m(\ell^{-1})$$
since a derivative costs $\ell^{-1}$ and the expected count in the supports is $O_m(\ell)$. After the ordinary coordinate change the macroscopic means follow from the same first moment calculation and the current transformation.

Let $P_I$ be the strong limit of $P_m$. The powers of $S_m$ in the norm formula converge strongly by their explicit expressions. On a smooth packet compressed about zero, $P_I$ acts as the identity in the limit, also on its Hilbert transform. Indeed the packet eventually lies in $I$. Approximate the transform in seminorm by a compact test before dilation and use dilation invariance. On a packet translated to the right, $P_I$ tends to zero, also on its Hilbert transform. To see this, the $L^2$ norm of tests supported in $I$ is controlled by their seminorm by integrating against the complement of a larger interval. In the pairing with such tests, $|D|$ applied to the translated packet tends to zero locally in $L^2$, where $|D|$ has multiplier $|\xi|$. The same holds for the transform.

Apply these observations to the compact approximants of Theorem \ref{formation}. For the slow packet the smooth coordinate change freezes to an affine map and the smooth coefficients to their values at zero, with errors tending to zero in seminorm by rescaling. The density multiplier $r$ and the velocity multiplier $1/r$ replace $q_R$ by $q_h$ in its covariance. For the fast packet they are both one in the limit. Mixed terms tend to zero by separation as in Proposition \ref{sudden}, using also $|D|\mathcal H=-\partial_X$ for the mixed density and velocity pairing. The forms are bounded on $H^{1/2}$ uniformly in $m$ by $r>0$ and the bounds on the coordinate change. Removing the approximations proves the result.
\end{proof}

The order of the limits in this construction is essential. There is no estimate on the energy cost uniform in the number of measurements. We have realized the initial covariances by many body wave functions at fixed coupling. Their long time evolution in this construction is the acoustic one.

\section{Energy bounds and the stress identity}\label{fields}

We study the cost in excitation energy of a large density or current reading in the uniform gas at fixed $g$. This controls the readings after the gas has been set in motion by a weak potential. Take $P=2\pi$ by choosing the unit of macroscopic length and the same unit of time. In the rest frame put
$$L=2\pi/\varepsilon,\qquad n=N/L,\qquad
 \mathcal{E}=(H^0-E_0)/\varepsilon,\qquad P_R={\bf1}_{[0,R]}(\mathcal{E}),$$
where $H^0$ is the uniform Hamiltonian without boost and $E_0$ its ground energy. We take $n,g>0$ fixed. In this calculation use the operators
$$X(f)=\sum_j f(X_j)-N f_0,\qquad
 J(k)=\tfrac12\sum_j\{k(X_j),-i\partial_{x_j}\},\qquad X_r=X(e^{irX}).$$
Braces denote the anticommutator. These fields are centered once in the uniform rest sea. The boost adds $\beta X(k)$ to the current after subtraction of the uniform mean. We need an estimate on vectors other than the ground state, since a potential of size $\varepsilon$ acts with strength one in macroscopic time.

\begin{samepage}
\begin{thm}\label{energyfield}
For smooth periodic tests, uniformly in the size of the ring,
$$\|X(f)\psi\|+\|J(k)\psi\|\le C_{f,k}\|(1+\mathcal{E})^{1/2}\psi\|.$$
The constant is bounded by a fixed finite number of smooth norms. In addition for either field $F$ and $R\ge1$ we have $\|\mathcal{E}^{1/2}F P_R\|\le C_F R$.
\end{thm}
\end{samepage}

\begin{proof}
We first prove $\|X_rP_R\|\le C(1+|r|)\sqrt R$ for $r\ne0$. Let $m$ be the total momentum in units $2\pi/L$. There is an energy cost for changing $m$ modulo $N$,
$$\mathcal{E}\ge a\,{\rm dist}(m,N\mathbb Z),\qquad
 a=\frac{\pi n}{2(1+2n/g)^2}.$$
In fact write the ordered Bethe numbers as $I_i^0+d_i$ with $I_i^0=i-(N+1)/2$. The displacements are increasing in the weak sense, with sum $m$. The interpolation in the proof of Theorem 2.3 of \cite{VII}, retaining the mean term, gives
$$\mathcal{E}\ge a\sum_{j=1}^{N-1}\min(j,N-j)(d_{j+1}-d_j)+\pi n(m/N)^2.$$
Indeed along the segment of Bethe numbers the dressed velocities have successive gaps at least $2\pi/(L(1+2n/g)^2)$ by Lemma 1.1 there. Multiply by the displacements, subtract their mean and sum by parts, using $j(N-j)\ge N\min(j,N-j)/2$. The sum displayed is $\sum_i|d_i-d_{(N+1)/2}|$. The completeness theorem of Dorlas \cite{Dor} gives the operator bound in each momentum sector.

Write $u=X_r$ as a function of the positions. In a single sector $m$ take a unit vector $\psi$ of energy support in $[0,R]$ maximizing $\|u\psi\|=S$. For an integer $k\ge1$ use 2 multipliers
$$F_\pm=|u|\exp(\pm ik\arg u),$$
zero at the origin. They are Lipschitz, with gradient bounded by $k$ times that of $u$. They change momentum by $\pm kr$ while preserving the modulus of the reading. If $k|r|\le N/4$, the sum of the 2 new distances from $N\mathbb Z$ is at least $2k|r|$. Averaging the 2 energies gives
$$\begin{aligned}
 a k|r| S^2&\le\tfrac12\sum_\pm\|\mathcal{E}^{1/2}F_\pm\psi\|^2\\
 &= {\rm Re}\langle u\psi,u\mathcal{E}\psi\rangle+
 \frac{\varepsilon}2\sum_j\|(\partial_{X_j}F_+)\psi\|^2
 \le RS^2+\pi n k^2r^2.
\end{aligned}$$
The phase terms cancel in the kinetic energy and the contact term commutes with the multipliers. The last inequality uses the same sector and energy cutoff for $\mathcal{E}\psi$. Take $k=\lceil 2R/(a|r|)\rceil$. This proves the required bound when $2R/a+|r|\le N/4$. The sectors add orthogonally.

For $|r|$ larger than a fixed small multiple of $N$ the bound follows from $|u|\le N$. To handle $R$ larger than a fixed multiple of $N$ we give a separate estimate. Choose a fraction $b$ in $[1/4,3/4]$ with $|\sin(\pi rb)|\ge1/2$. Split the physical circle into arcs of lengths $bL,(1-b)L$. Use smooth real cutoffs $\chi_1^2+\chi_2^2=1$ equal to the respective indicators except within one physical unit of the ends, with bounded derivatives. Translate the cutoffs by $y$ and average uniformly in $y$. We may take $L$ large.

Localize each coordinate by this partition and sum the energies over the assignments of coordinates to arcs. The added kinetic term averaged in $y$ is $O(N/L)=O(1)$. For an assignment with counts $m_1,m_2$ drop the repulsive contacts between groups. Each group is symmetric and supported in an interval of length $B_i$ equal to the corresponding arc length plus $2$. Its wave function can be used on the periodic interval by zero trace at the ends. Thus the lower bound on energy in that component, per squared norm, is
$$\sum_{i=1}^2 B_i e_g(m_i/B_i)-O(L^{-1})$$
by Proposition 1.3 of \cite{VII}, uniformly since the densities are bounded. On this compact density interval $e_g(d)$ exceeds its tangent at $n$ by at least $c_0(d-n)^2$ with $c_0>0$. This follows by strict convexity, $e_g''(n)>0$ and continuity at zero. The tangent terms sum to $Le_g(n)+O(1)$. For a unit vector in $P_R$ the resulting average of $(m_1-bN)^2$ with weights the squared norms is bounded by $C L(1+\varepsilon R)$.

At fixed positions and translation the average count over assignments is $\sum_j\chi_1^2(x_j-y)$. Apply Jensen's inequality and take the Fourier coefficient in $y$ of index $-r$. Its modulus is $|u|$ times the modulus of the corresponding coefficient of $\chi_1^2$, at least $1/(2\pi|r|)-O(1/L)$. Hence for $|r|$ below a sufficiently small multiple of $N$ we obtain $S^2\le C r^2(N+R)$. This completes the density bound for every $R$.

For a real current test $k$ the form
$$\mathcal{E}+tJ(k)+\frac{t^2\varepsilon}2\sum_j k(X_j)^2$$
is positive for all real $t$. Indeed the kinetic energy with the added vector potential dominates the kinetic energy of the modulus of the wave function. Optimizing gives $\|P_{2R}J(k)P_{2R}\|\le C_k\sqrt R$.

To remove the output cutoff let $\mathcal{U}_s$ transport the particles by the flow $\phi_s$ of $k(\varepsilon x)$ with the square root Jacobian, so $\mathcal{U}'_0=-iJ(k)$. For a unit vector $\psi$ in $P_R$,
$$\begin{aligned}
 \|\mathcal{E}^{1/2}J(k)\psi\|^2-{\rm Re}\langle J(k)\psi,J(k)\mathcal{E}\psi\rangle
 &=\tfrac12\partial_s^2\|\mathcal{E}^{1/2}\mathcal{U}_s\psi\|^2\big|_0\\
 &\le C_k(1+\varepsilon^2R).
\end{aligned}$$
The differentiation in form norm is valid on finite sums of Bethe waves. The flow preserves the ordering regions, the functions are smooth on their closures and the traces agree, as in Lemma 6.2 of \cite{VII}. With $w=1/\phi_s'$ the pulled back kinetic term uses $w\partial_x+w'/2$ and the contact term gains one factor $w$ on the collision face. At zero the derivatives of $w$ of orders $j=1,2$ in $s$ are $O_k(\varepsilon^j)$, with one more power for their spatial derivatives. Before division by $\varepsilon$ the second variation therefore costs at most $C_k\varepsilon^2\langle H^0+N\rangle$. This proves the estimate.

Writing $S=\|J(k)P_R\|$ and splitting the output at $2R$ gives
$$S^2\le C_k R+(RS^2+C_k(1+\varepsilon^2R))/(2R).$$
Absorption gives $S\le C_k\sqrt R$ and the asserted estimate with $\mathcal{E}^{1/2}$ on the output. For $X_r$ the latter follows from the same averaged energy identity with $k=1$ in the angular multipliers and the density bound.

Finally let $D_j$ project onto $2^j\le1+\mathcal{E}<2^{j+1}$, $j\ge0$. For $i\ge j$ the output estimate gives $\|D_i F D_j\|\le C_F 2^{j-i/2}$, including the lowest band by the first bound. For $i<j$ use the adjoint. After division by $2^{j/2}$ the block norms are bounded by $C_F 2^{-|i-j|/2}$. Summing by convolution on square summable sequences proves the claim. The mode constants grow at most polynomially, so smooth tests follow by Fourier summation.
\end{proof}

There is a useful time dependent consequence. Write $M=J(1)/\varepsilon$ for the integer momentum operator. After removal of scalars the boosted evolution for $V=\varepsilon W$ has generator
$$\mathcal{E}+\beta M+X(W(t)).$$
Let $\mathcal{U}(t,t_0)$ be its propagator. Since $[\mathcal{E},X(W)]=-iJ(W')$, for a unit vector we have
$$\sup_t\|(1+\mathcal{E})\mathcal{U}(t,t_0)\psi\|^{1/2}
 \le\|(1+\mathcal{E})\psi\|^{1/2}+C\int\|W(t)\|_{C^k}\,dt$$
for some fixed $k$. Indeed the derivative of the norm before taking its square root is bounded by $\|J(W')\mathcal{U}\psi\|$, and Theorem \ref{energyfield} applies. One can first compress the drive to a spectral interval of $\mathcal{E}$, which preserves the commutator estimate, and then remove the compression by bounded perturbation at fixed $N$ and lower semicontinuity. In particular the bound is independent of the duration for bounded integrated strength.

\subsection*{The stress in a moving gas}

We use the exact flux $\Pi_\ell$ of momentum. For the evolving state write $N_\ell,J_\ell,\Pi_\ell$ for the centered fields in the Heisenberg picture, at macroscopic time $t$. Put
$$B_\ell(k,t)=\Pi_\ell(k,t)-2J_\ell(vk,t)-N_\ell((c^2-v^2)k,t).$$
The coefficients are those of the smooth target at the same time. To see the origin of this combination, write the Euler momentum flux as $j^2/n+\mathsf p(n)$ with $\mathsf p'(n)=c^2$. Its differential at $j=nv$ is
$$2v\,\delta j+(c^2-v^2)\,\delta n.$$
Thus $B_\ell$ measures the part of the centered momentum flux left over after this linearization. At a sonic point the coefficient of $\delta n$ vanishes. For a final density test take the backward column $x(t)$ of Section \ref{gas} with $x(t_1)=(f,0)^t$.

\pagebreak[2]
\begin{samepage}
\begin{prop}\label{defect}
At fixed $g>0$ the difference between the final centered density vector and the initial vector tested against $x(t_0)$ is
$$\int_{t_0}^{t_1} B_\ell\big((x_2(t)/n(t))',t\big)\,dt$$
on the initial state, whenever the integrated conservation laws hold on these tests. Thus vanishing of the norm of this one integral for each fixed test and preparation time gives acoustic convergence of the density variance from the cold uniform initial covariance.
\end{prop}
\end{samepage}

\begin{proof}
Differentiate the centered combination $N_\ell(x_1-vx_2/n)+J_\ell(x_2/n)$ in forward time. Use $\partial_t N_\ell(k)=J_\ell(k')$ and $\partial_t J_\ell(k)=\Pi_\ell(k')-N_\ell(V'k)$ for fixed tests. After subtracting the displayed stress the remaining coefficients cancel by the continuity and velocity equations and $x_t=-\left(\begin{smallmatrix}v&c^2/n\\n&v\end{smallmatrix}\right)x'$. Integrate and use the triangle inequality for the final assertion.
\end{proof}

\section{Dynamics at the 2 edges of the Bethe sea}

Put $Z_*=Z(Q)$ and define $m_*$ by
$$ Z_*^2=\pi n/c,\qquad
 \frac1{m_*}=\frac{1+nc_n/c}{2Z_*},\qquad c_n=\partial_n c.$$
Here $m_*$ is the effective mass of the edge excitations, in units of the atomic mass. See Matveev and Pustilnik \cite{MP} and Corollary 8.5 of \cite{VII}. We describe precisely the Hilbert space needed in the limit. The discrete labels are important even for smooth flows. For the description by particles and holes at the 2 Fermi points see Kozlowski and Maillet \cite{KM}.

By the energy bound on Bethe numbers, in any fixed interval of $\mathcal{E}$ the middle displacement $d_{(N+1)/2}=\nu$ is bounded, and after subtracting $\nu$ only boundedly many numbers at either end can move, by bounded amounts. Measure positions at the ends by
$$j=I-\nu-\sigma N/2,\qquad \sigma=+1,-1.$$
They are half integers. At the right end the reference occupations are $j<0$, at the left end $j>0$. At each end allow finite changes with equal numbers added and removed. Write $\Delta n_{\sigma j}$ for the change from the reference occupation. Use the orthonormal basis of these pairs of configurations and the integer $\nu$. We call $\nu$ the winding. Increasing it by one translates every Bethe number by one and leaves both end configurations unchanged. Define diagonal operators
$$d_\sigma=\sum_j \sigma j\,\Delta n_{\sigma j},\qquad
 K_\sigma=\sum_j\frac{j^2}{2m_*}\Delta n_{\sigma j},\qquad
 d=d_++d_-,\qquad m'=d_+-d_-.$$
Both degrees $d_\sigma$ are integers $\ge0$. Each cutoff in $d+\nu^2$ is finite and embeds isometrically by the labels into the Bethe basis for all sufficiently large $N$. Conversely every low energy state is accounted for. We compare vectors by these embeddings, taking limits first on finite sets of labels and requiring the norm outside such sets to be uniformly small as the sets increase.

Let $R_r$ move one occupied place $j$ to a vacant place $j+r$ at the right end, summing over all choices with sign $(-1)^b$ where $b$ counts occupied places strictly between the initial and final places. Define $L_r$ at the left end by the same rule. Take $R_0=L_0=0$ and use $R(f)=\sum_r f_rR_r$, and likewise for $L(f)$.

\pagebreak[2]
\begin{samepage}
\begin{lem}\label{edgesigned}
On every fixed finite set of labels we have $M=N\nu+m'$ and
$$\mathcal{E}=\pi n\nu^2+cd+\varepsilon(K_++K_-+\nu m')+O(\varepsilon^2).$$
For $r\ne0$ the fields on these inputs converge in norm to
$$X_r\longrightarrow Z_*(R_r+L_r),\qquad
 J(e^{irX})\longrightarrow cZ_*(R_r-L_r).$$
The zero modes are $0$ and $2\pi n\nu$ in the limit. The assertions on the fields hold also after summation against smooth Fourier coefficients.
\end{lem}
\end{samepage}

\begin{proof}
A common shift $\nu$ translates the rapidities by $\varepsilon \nu$, giving the 2 terms involving $\nu$ in the energy. For $\nu=0$ interpolate each changed number $I$ to $I+r$ linearly with parameter $u$ on $[0,1]$. The derivative of $\mathcal{E}$ is the sum of the changes $r$ times the dressed velocities at the corresponding places. Uniformly on the path the velocity at such a place is
$$\sigma c+\frac{\varepsilon}{m_*}(j+ur)+O(\varepsilon^2).$$
Indeed in the variable $I/L$ the midpoint rule for the ground interval has error $O(L^{-2})$ on smooth functions. Moving finitely many nodes by $O(1/L)$ preserves this error. Substituting the continuum roots and velocities in the discrete equations therefore has this accuracy, also at the moved nodes by smooth extension. The inverse of the normalized Bethe Jacobian $G/L$ has supremum norm one, as in Proposition 1.3 of \cite{VII}. The velocity as a function of rapidity is the dressed momentum divided by the dressed unit, with derivative $Z_*/m_*$ at either end by Corollary 8.5 there. The rapidity derivative with respect to $I/L$ is $2\pi/Z_*$. This gives the formula including paths with crossing labels, since the Bethe equations are smooth for labeled real data. Integration yields the stated curvature terms.

We give details on the density because relative signs matter for a driven state. Fix $r\ne0$. At bounded energy a transition with momentum transfer $r$ preserves $\nu$ for large $N$. Use the finite volume density determinant of De Nardis and Panfil \cite{DP} in the form used for Theorem 2.1 and Proposition 8.6 of \cite{VII}. The initial sea may already have particles and holes at the ends. Match the 2 sets of Bethe numbers at common places and pair the remaining holes and new places at each end. Write $\lambda_j,\mu_j$ for the paired rapidities, $\delta_j=\mu_j-\lambda_j$, and let $b$ be the number of holes. Here $j$ indexes all roots. Set
$$\begin{aligned}
 K(x)&=2g/(g^2+x^2),\quad K_{jk}=K(\lambda_j-\lambda_k),\quad
 A_j=L+\sum_k K_{jk},\quad G_{jk}=A_j{\bf1}_{j=k}-K_{jk},\\
 V_j&=\prod_s\frac{\mu_s-\lambda_j+ig}{\lambda_s-\lambda_j+ig},\qquad
 D_j=V_j-\overline V_j,\qquad
 P_j=\prod_{s\ne j}\left(1+\frac{\delta_s}{\lambda_s-\lambda_j}\right).
\end{aligned}$$
Choose any hole $h$. The modulus of the integrated density entry is
$$\begin{aligned}
 &\frac{2\pi |r|}{A_h|\delta_h|}\,
 \frac{\prod_j A_j}{\sqrt{\det G\det G_\mu}}\,|\det T|
 \prod_{jk}\left|\frac{\lambda_j-\lambda_k+ig}{\mu_j-\lambda_k+ig}\right|^{1/2}
 \prod_{j<k}\left|1+\frac{\delta_j\delta_k}{(\mu_j-\lambda_k)(\lambda_j-\mu_k)}\right|,\\
 &T_{jk}=\frac{iD_j}{A_j\delta_j}{\bf1}_{j=k}
      -\frac{P_j}{A_j}(K_{jk}-K_{hk}),\qquad j,k\ne h,
\end{aligned}$$
where $G_\mu$ is the corresponding matrix on the second set of roots.

Here $\sum_j|\delta_j|\le C/L$ by the column sums of the inverse averaged Jacobian. At common places $\delta_j=O(L^{-2})$ by the individual equations and at a hole $\delta_j$ is its number change times $2\pi/A_j$ up to $O(L^{-2})$. For distinct indices the mixed distances in the product are bounded below by $c_0|j-k|/L$ for a fixed choice of labels, with the original roots sorted. Indeed the counting functions for the 2 sets differ by $O(L^{-2})$ after division by $L$. The numbers compared are distinct, and for large index separations their difference is at least half the separation. This argument allows an internal vacancy at an edge.

At common places use the exact phase identity
$$-2\arg V_j=\int_{\lambda_j}^{\mu_j}\left(L+\sum_s K(t-\mu_s)\right)dt$$
with phase near zero. It gives $iD_j/(A_j\delta_j)=|V_j|(1+O(L^{-2}))$ even by continuity at a zero shift. Indeed the change of the sum of kernels in the integral from its initial value is $O(L^{-1})$. For fixed volume the possible common root coincidences are isolated by analyticity since at a common number the leading shift at large $g$ is $4\pi r/(gL^2)$, and $iD_j$ has leading term $4\pi r/(gL)$. This justifies the cancellation in the determinant.

The product of all $|V_j|$ with the smooth double product is $1+O(1/L)$ after including or omitting any fixed number of factors $|V_j|$. For the full product take logarithms, use the evenness of $\log|x+ig|$ and bound its mixed second differences by $C|\delta_j\delta_k|$. Also $|V_j|=1+O(1/L)$. The last product is bounded by the mixed distance estimate. The normalized Gaudin determinant $\det({\rm diag}(A_j)^{-1}G)$ stays bounded below by a positive constant. Indeed the normalized kernel is similar to a positive semidefinite matrix, with bounded trace and spectral radius at most $1-L/\max A_j$. The ratio $\det G_\mu/\det G$ tends to one by the same normalization, since the summed absolute change of the kernel entries is $O(1)$ and the inverse Gaudin norm is at most $1/L$.

The $P_j$ are bounded by spacing. At each of the $b-1$ remaining holes all row entries of $T$ are $O(1/L)$ since $D_j=O(1/L)$. The other rows are a bounded diagonal of modulus at most $1+C/L$ plus entries $O(1/L)$. Expanding in minors of the latter entries gives $|\det T|=O(L^{1-b})$. Indeed after multiplying the hole rows by $L$, an order $k$ minor with $l$ such rows costs at most $(C\sqrt k)^k L^{l-k}$ by Hadamard's inequality and there are at most $2^b N^{k-l}/(k-l)!$ choices. This proves vanishing for $b\ge2$.

For $b=1$ the last product tends to one, since at most one shift is of order $1/L$ and the squared reciprocal index distances are summable. Divide the rows of $T$ by their diagonal factors $iD_j/(A_j\delta_j)$. The resulting determinant differs by $o(1)$ from
$$\det(1+B),\qquad B_{jk}=-(K_{jk}-K_{hk})/A_j,$$
where row $h$ of $B$ is zero. In fact isolating the factor $s=h$ gives $P_j=1+O(\log L/L+1/|j-h|)$. The errors in the rows of $B$ thus cost $o(1)$ in the mean after multiplication by $L$, and the same summable minor expansion proves the assertion. The rank one determinant formula gives
$$\frac{\det(1+B)}{\det({\rm diag}(A_j)^{-1}G)}=1+\sum_k K_{hk}/L=A_h/L.$$
Thus the entry has modulus $2\pi|r|/(L|\delta_h|)+o(1)=Z_*+o(1)$.

For this single change all estimates on the modulus are uniform for $g\ge g_0>0$. The kernel bounds, the inverse bounds and spacing are uniform there, and the matched phase calculation uses a relative error even for very small shifts. The midpoint estimate for $A_h/L$ is uniform by the same bounds, including the finite end displacements. In the ordered chamber choose the normalized Bethe wave with positive normalizing factor and coefficients
$$ {\rm sign}(\pi)\prod_{i<j}(1+i(\lambda_{\pi(j)}-\lambda_{\pi(i)})/g)$$
on the permuted plane waves, with rapidities sorted. Reflection followed by conjugation acts on every such wave by the same sign $(-1)^{N(N-1)/2}$ and fixes $X_r$. The entries are real. Since $Z_*\ge1$, for large $N$ their single change signs cannot vary on $[g_0,\infty)$. At infinity the ordered wave is a determinant and the sign counts the occupied places crossed. This fixes all signs at once.

Finally $[\mathcal{E},X_r]=rJ(e^{irX})$ gives the current entries. Theorem \ref{energyfield} bounds the norm of the output above energy $B$ by $C_R/\sqrt B$ on each fixed input window, for each field. This upgrades the entrywise computation to norm convergence and permits smooth Fourier summation.
\end{proof}

\subsection*{Evolution on the edge configurations}

The following rules specify how to use the matrix elements in time. In the limit write
$$\mathcal X(f)=Z_*(R(f)+L(f)),\qquad
 \mathcal J(k)=cZ_*(R(k)-L(k))+2\pi n\nu k_0.$$
The commutators on finite configurations are
$$[R_r,R_l]=-r{\bf1}_{r+l=0},\qquad
 [L_r,L_l]=r{\bf1}_{r+l=0},\qquad [R_r,L_l]=0.$$
Indeed truncate the shifts to $|j|<B$. For matrices on these places the induced sums of moves have commutator given by the matrix commutator, since terms acting on distinct particles cancel. In the commutator of 2 shifts only the ends of the truncation remain. On a fixed configuration one end is full and the other empty. Only a return to the same place contributes, giving the indicated signed count. Also $R_r$ changes $d_+$ by $r$ and $L_r$ changes $d_-$ by $-r$.

\begin{samepage}
\begin{prop}\label{evolve}
Take smooth real potentials on the circle. The following comparisons hold on each fixed finite set of initial labels, in norm, also with a density or rest current reading at the final time.
\begin{itemize}
\item On a time interval of length $o(1/\varepsilon)$ let $V=\varepsilon W$ with $\int\|W(t)\|_{C^k}dt$ bounded for every fixed $k$. For bounded boost $\beta$ the microscopic evolution, up to scalar phases within each winding, is approximated by the evolution with generator
$$cd+\beta m'+\mathcal X(W(t)).$$
\item In winding zero take $\beta=-c+O(\varepsilon^2)$ and $V=\varepsilon^2 W_\varepsilon(X)$ with $W_\varepsilon\to W$ smoothly. At time $s/\varepsilon$, for bounded $s\ge0$, the limiting comparison is
$$e^{-2icsd_-/\varepsilon}
 \exp\big(-is(K_++K_-+Z_*R(W))\big).$$
\end{itemize}
The comparisons apply also to the adjoint evolution without a reading and to the corresponding Heisenberg fields. In the second assertion the fast rotation is retained on both sides of any Heisenberg reading.
\end{prop}
\end{samepage}

\begin{proof}
We detail the approximation since taking a limit of individual matrix entries inside a propagator can lose part of the variance. In each fixed winding truncate first at $d\le B$ in the comparison space. The move sums of index $r$ on degree $d$ have norm at most $C(1+|r|)\sqrt{1+d}$. Indeed a configuration of degree $d$ has at most $\sqrt d$ particles above its sea and as many holes, on either side in the corresponding orientation. Each shift has at most $|r|+2\sqrt d$ possible moves, and the same count at the output with degree at most $d+|r|$ controls the column and row sums. This remains true with any further truncation of the places.

Consequently $[(1+d)^k,F](1+d)^{-k}$ is bounded uniformly in the truncation for every positive integer $k$ and every smooth sum $F$ of moves. For one shift take the difference of the 2 powers at degrees differing by $|r|$, then sum using rapid decay. All diagonal parts commute with $d$. Differentiating the weighted norms and integrating thus bounds every $\|(1+d)^k\psi\|$ for finite initial data, uniformly in $B$ and in time under the stated integrated bounds. The residual from omitted moves tends to zero uniformly in integrated norm. For inputs above $B/2$ use these moment bounds and for lower inputs use the Fourier tail above $B/2$. This proves convergence of the truncated propagators by Duhamel's formula, also backwards. It defines unitary evolutions and justifies the calculations of commutators on smooth vectors by truncation. For time independent generators we use exponential notation for these groups.

For the first comparison embed the truncated solution into the microscopic space, with the phase for $\pi n\nu^2+\beta N\nu$ restored. Lemma \ref{edgesigned} gives an integrated diagonal error $O_B(\varepsilon |t-t_0|)$ and an error tending to zero from replacing the drive by its full microscopic action. For the latter use convergence on the finite input set, first for bounded Fourier indices, then the uniform polynomial bounds and the integrated smooth norms. The residual left from the comparison cutoff tends to zero as $B\to\infty$ by the preceding argument. This proves the norm comparison in the stated order. No separation of the boosted energies is required.

For the second comparison the diagonal part on a fixed set in time $s$ is
$$2cd_-/\varepsilon+K_++K_-+O_B(\varepsilon).$$
First keep both $Z_*R(W)$ and $Z_*L(W)$ in the truncated equation. The same residual proof applies over the bounded $s$ interval. Remove the fast rotation on this finite set. Every left move now carries a factor $\exp(-2icrs/\varepsilon)$ with $r\ne0$. All remaining coefficients and the derivative of the rotated solution are bounded independently of $\varepsilon$ at fixed $B$. Integrating once by parts in the variation of constants formula removes the left moves at cost $O_B(\varepsilon)$. The right moves commute with the rotation. Removing the cutoff proves the formula.

For a final field the exact evolved vectors have bounded $(1+\mathcal{E})$ norm by the evolution estimate after Theorem \ref{energyfield}. The embedded approximations have the same bound in upper limit by the moment estimates and Lemma \ref{edgesigned}. Thus their norm difference tending to zero suffices, by interpolation and Theorem \ref{energyfield}, to apply the field. On the finite approximants use Lemma \ref{edgesigned} once more. The resulting comparison vectors have uniformly small tails outside large finite label sets. The reverse propagator can therefore be compared on these vectors as well. Constant winding phases cancel in Heisenberg fields because the limiting fields preserve winding.
\end{proof}

\section{The integrated stress and the sonic time scale}

There are 2 distinct limits in the question of sharpness, the number of particles and the duration of the hold. For a fixed profile the acoustic result handles arbitrarily long holds and the microscopic variation gives the first correction at $\lambda=0$. We now keep $g$ finite and allow the amplitude of the profile to decrease with the size of the ring.

Let $n_\varepsilon,v_\varepsilon$ be the exact smooth Euler target on the ring, starting with $n,\beta$, and write $c_\varepsilon=c(n_\varepsilon)$. Use the centered fields of Proposition \ref{defect}. If the initial vector varies, center in its own evolution. We include terminal velocity tests by using the same identity with an arbitrary final column. The momentum law is an identity of forms. More explicitly the rest flux on a test $h$ is
$$\sum_j p_j h(X_j)p_j-\frac{\varepsilon^2}4\sum_j h''(X_j)
  +g\sum_{i<j}\delta(x_i-x_j)h(X_i),\qquad p_j=-i\partial_{x_j}.$$
This follows by differentiating the kinetic and contact forms along the flow of a current test, as in Theorem \ref{energyfield}. The boost adds $2\beta J(h)+\beta^2\sum_j h(X_j)$ with $J$ as in Section \ref{fields}. Subtract the expectation of the full expression to obtain the centered flux. For the integrated law one may pair against a second vector in the operator domain and differentiate the current pairing. At fixed $N$ smooth symmetric potentials preserve this domain, and the form calculation extends from finite Bethe sums by graph approximation. The endpoint difference then extends the integrated form on the initial vector to a Hilbert space vector. No square of a contact delta is taken.

\pagebreak[2]
\begin{samepage}
\begin{thm}\label{integrated}
Fix any $g>0$. Suppose $V=\varepsilon W$ up to an additive function of time, with the integrated bounds of Proposition \ref{evolve}, and
$$\delta_k(t)=\|n_\varepsilon(t)-n\|_{C^k}+
 \|v_\varepsilon(t)-\beta\|_{C^k},\qquad
 \sup_t\delta_k(t)+\int\delta_k(t)\,dt\longrightarrow0$$
for every fixed $k$. On intervals of length $o(1/\varepsilon)$, for a bounded smooth family of terminal columns, the integrated centered stress satisfies
$$\left\|\int_{t_0}^{t_1} B_\ell\big((x_2(t)/n_\varepsilon(t))',t\big)\,dt\,\psi\right\|
 \longrightarrow0.$$
The convergence is uniform on unit initial vectors with $\|(1+\mathcal{E})\psi\|$ bounded, for bounded boosts. In particular it holds for the boosted uniform sea.
\end{thm}
\end{samepage}

\begin{proof}
Consider first the constant coefficient acoustic equation of the initial gas. In the limiting dynamics of the first comparison the fields $\mathcal X,\mathcal J+\beta\mathcal X$ obey exactly that linear equation up to a scalar force. Indeed $R_r,L_r$ have free frequencies $(\beta+c)r,(\beta-c)r$. The drive commutes with the density, and its contribution to the current derivative on $k$ is
$$i[\mathcal X(W),\mathcal J(k)]=-n\int_0^{2\pi}W'k\,dX$$
by the move commutators and $cZ_*^2=\pi n$. The zero mode $2\pi n\nu$ of the rest current is conserved. Integrating gives the backward transport of the column, plus a scalar independent of the winding and bounded by the integrated strength. In particular the scalar disappears on centering.

By Proposition \ref{evolve} the difference from this constant coefficient identity tends to zero on every fixed energy window. For the initial tail $\psi_>={\bf1}_{\mathcal{E}>R}\psi$ the norm is $O(1/R)$. Its evolved $(1+\mathcal{E})$ norm remains bounded by homogeneity of the evolution estimate. Thus either endpoint reading on this tail costs $O(R^{-1/2})$ by Theorem \ref{energyfield} and interpolation. This proves the identity up to vanishing norm on the stated initial vectors. Subtracting the expectation costs at most a factor $2$ in the error.

Finally both backward columns stay bounded in every smooth norm and differ by $o(1)$ there. To see this use the 2 sound variables, in which the constant transports are translations. The spatial derivatives of the speeds and the mixing coefficients themselves have integral $o(1)$ in any fixed spatial smooth norm. For the time derivative of $q$ use continuity. Differentiating along the characteristics and then comparing with the constant solution gives the assertion by Gronwall's inequality. Conversion to density and current tests costs $o(1)$ at either endpoint, with uniformly bounded field norms after centering. Proposition \ref{defect} proves the result.
\end{proof}

For the uniform sea, on a fixed time interval this proof also gives vanishing of the integrated stress against any smooth spatial derivative $k'(t,X)$ with bounded smooth norms. Indeed use the momentum law to replace the integrated flux by the current endpoints, the time derivative test and the force term. After centering the last term is $O(\varepsilon\int\|W\|_{C^j})$ for some $j$, by Theorem \ref{energyfield}. The other terms converge uniformly to the homogeneous acoustic identities by the first comparison. This argument uses the bounded duration when integrating the errors.

\subsection*{A crossing with a small slope}

Here is an exact family of transonic preparations to which the estimate applies. Choose a smooth real mean zero function $b$ with $b(0)=0$, $b'(0)>0$, and prescribe
$$n_*=n+\varepsilon b,\qquad v_*=-nc/n_*,\qquad
 p=2\pi b/Z_*,\qquad \phi'=p,\qquad \phi_0=0.$$
The symbol $p$ now denotes a function on the circle. Use the switch of Proposition \ref{prepare} with the periodic primitive of $b$ in the current formula and fix the mean velocity at $\beta=(v_*)_0$. There is no need to change the profile away from the observations. Other crossings on the ring are allowed. The constraints on mass and circulation hold exactly. Taylor expansion gives
$$\begin{aligned}
 \beta&=-c+O(\varepsilon^2),&
 v_*+c(n_*)&=\varepsilon p/m_*+O(\varepsilon^2),\\
 G&=\varepsilon p'(0)/m_*+O(\varepsilon^2),&
 V_*&=-\varepsilon^2 p^2/(2m_*Z_*)+O(\varepsilon^3)
\end{aligned}$$
up to a spatial constant in $V_*$. Indeed the first derivative of the Bernoulli potential vanishes at $n$ and the coefficient of $\varepsilon^2$ is $-(c/n)(c/n+c_n)b^2$. The identities for $Z_*,m_*$ give both formulas involving $p$.

During the ramp $V=\varepsilon W$ with $W$ smoothly bounded and convergent, and the density and velocity deviations are $O(\varepsilon)$ in every smooth norm. Thus Theorem \ref{integrated} applies through the ramp and any hold $T=o(1/\varepsilon)$. The limiting variance on the uniform initial sea is
$$Z_*^2\sum_{r\ne0}|r|\,|f_r|^2.$$
In particular the sharp value follows for a narrow probe. The slope times the elapsed time still tends to zero. To observe an order one change of scale near the sonic point one needs a longer experiment.

\subsection*{Keeping the product of slope and time finite}

Put $T=s/\varepsilon$ for fixed $s\ge0$. Use the space of antiperiodic functions on $[0,2\pi]$, with orthonormal basis $e^{ijX}$ for $j\in\mathbb Z+1/2$ and normalized measure. Write $D_x=-i\partial_X$, let $P_-,P_+$ project onto negative and positive indices, and set
$$h_p=\frac{D_x^2+D_xp+pD_x}{2m_*},\qquad h_0=\frac{D_x^2}{2m_*},\qquad
 \dot\Phi_s(X)=p(\Phi_s(X))/m_*,\quad \Phi_0(X)=X.$$
The products with a function in an operator formula use multiplication. We denote the Hilbert-Schmidt norm by $\|\cdot\|_{\rm HS}$. The microscopic variance involves a one particle equation with a second derivative. The acoustic variance involves the ordinary flow $\Phi_s$.

\begin{samepage}
\begin{thm}\label{critical}
For the crossing just constructed, start with the boosted uniform sea and take a smooth complex density test $f$. As $\varepsilon\downarrow0$ with $T=s/\varepsilon$, the microscopic and acoustic variances respectively tend to
$$\begin{aligned}
 \mathcal V_{\rm mic}(s,f)&=Z_*^2\left(\|P_+e^{is h_p}f e^{-is h_p}P_-\|_{\rm HS}^2
       +\sum_{r<0}|r|\,|f_r|^2\right),\\
 \mathcal V_{\rm ac}(s,f)&=Z_*^2\left(\|P_+(f\circ\Phi_s)P_-\|_{\rm HS}^2
       +\sum_{r<0}|r|\,|f_r|^2\right).
\end{aligned}$$
The squared norm of the integrated stress in Proposition \ref{defect} tends to
$$\begin{aligned}
 Z_*^2\big(&\|P_+(e^{is h_p}f e^{-is h_p}-f\circ\Phi_s)P_-\|_{\rm HS}^2\\
 &+\|P_-(e^{is h_0}f e^{-is h_0}-f)P_+\|_{\rm HS}^2\big).
\end{aligned}$$
These limits are uniform for $s$ in bounded intervals.
\end{thm}
\end{samepage}

\begin{proof}
We first identify the state prepared by the ramp, including its action on one additional reading. On $[-1,0]$ write the first order density and velocity changes as $\rho,u$ and the limiting potential divided by $\varepsilon$ as $W$. Their equations are
$$\rho_t-c\rho'+nu'=0,\qquad u_t-cu'+c^2\rho'/n=-W'.$$
Initially both are zero. At the end $\rho=b$ and $u=cb/n$. The 2 parts $\rho_\pm=(\rho\pm nu/c)/2$ obey
$$\partial_t\rho_+=-Z_*^2 W'/(2\pi),\qquad
 (\partial_t-2c\partial_X)\rho_-=Z_*^2 W'/(2\pi).$$
In particular $\rho_+=b$ and $\rho_-=0$ at the end.

By Proposition \ref{evolve} the ramp acts in winding zero with generator $2cd_-+Z_*(R(W)+L(W))$ in the limit. Remove the free evolution on the right of the propagator. Up to a scalar phase the remaining factor is the exponential of the sum of the time integrated transported drives times $-i$. This follows by the scalar commutators, first for time steps and then by the integrated bounds. More explicitly write the remaining factor as $\exp(iR(\phi_+)+iL(\phi_-))$. Its phases satisfy
$$\partial_t\phi_+=-Z_*W,\qquad
 (\partial_t-2c\partial_X)\phi_-=-Z_*W$$
modulo constants, with zero initial data. This can also be checked by differentiation since a second commutator with the exponent vanishes. Thus $Z_*\phi_+'/(2\pi)=\rho_+$ and $-Z_*\phi_-'/(2\pi)=\rho_-$. The full ramp propagator at its end is, up to phase,
$$e^{iR(\phi)}e^{-2icd_-}.$$
This calculation explains why the fast wave is in its vacuum and why the displacement of the slow wave is independent of the switch.

We may compose the 2 comparisons. Approximate the ramp output on a fixed finite set of labels using the degree bounds. During the hold the state error is preserved by unitarity. For the final reading use interpolation with the uniform $(1+\mathcal{E})$ bound on the combined time interval, since the integrated strength on the hold is bounded for bounded $s$. This applies also to the inverse evolution on the vectors produced by the reading, by the finite set approximation in Proposition \ref{evolve}.

For the hold, Proposition \ref{evolve} gives the right generator $K_+-R(p^2)/(2m_*)$ in time $s$. On the left we have $K_-$ and the translation through $-2cT$. To combine the ramp and the hold in a Heisenberg reading, conjugate on the right sea by the phase of the ramp. The one particle generator becomes
$$e^{-i\phi}\frac{D_x^2-p^2}{2m_*}e^{i\phi}
 =\frac{(D_x+p)^2-p^2}{2m_*}=h_p.$$
The measurement $f$ commutes with the phase. The term $p^2$ from changing the wave function cancels the Bernoulli potential.

Here are details justifying the one particle calculation with infinitely many occupied places. Restrict both seas to $|j|<B$, using ordinary exterior products of occupied orbitals. Use the compressed multiplication matrices for the phase, hold potential and reading, and subtract their reference traces in the sums of moves. The subtractions in the generators affect only a phase. The diagonal operators are the sums of the corresponding diagonal energies relative to the filled sea. On finite configurations the truncated moves agree eventually for each Fourier index, and their bounds in the proof of Proposition \ref{evolve} are uniform in $B$. The same truncation argument, first retaining a fixed degree cutoff, gives norm convergence of evolved vectors and of readings on them. Indeed the drive tails from a fixed degree set are controlled by the smooth Fourier tails, and the uniform degree bounds control the rest. This applies also to the phase pulse by treating its exponent as a generator on a unit interval.

For a one particle propagator $\mathcal{U}$ on the finite set of places the centered sum of $\mathcal{U}^*f\mathcal{U}$ acting on the right filled sea is precisely the vector of entries of $P_+ \mathcal{U}^* f \mathcal{U} P_-$ in the basis obtained by moving one occupied place, with the corresponding signs. Diagonal entries contribute only the mean and off-diagonal moves into occupied places vanish. These vectors for the 2 seas are orthogonal. Their entries have the stated limits as the number of places increases. In fact the compressed one particle phase and potential converge strongly with bounded norms, and the free diagonal groups preserve the cutoffs. Duhamel expansion in the bounded terms gives strong convergence of the one particle groups on bounded time intervals. The norm convergence of the vectors just proved prevents any loss in summing the squared entries. The gauge identity holds on the second Sobolev domain since $\phi$ is smooth. This proves the microscopic formula, using that the left translation and quadratic phases preserve the moduli of the entries. In particular
$$\|P_- f P_+\|_{\rm HS}^2=\sum_{r<0}|r|\,|f_r|^2.$$

We next compare the actual acoustic tests, retaining their phases. At the end of the hold the 2 acoustic inputs are $q f/\sqrt2+O(\varepsilon)$ with $q=\sqrt{n/c}$. In backward time measured in units of $1/\varepsilon$, the slow transport speed in the test equation tends to $p/m_*$ and the mixing coefficient $-wl/\varepsilon$ is $O(\varepsilon)$. The fast speed $z/\varepsilon$ has a large constant part. All derivatives of positive order of the speeds and all mixing coefficients are bounded. Differentiating the transport equations along their paths gives uniform smooth bounds on bounded $s$ intervals and also on the time derivative of the slow test. Thus the slow output is $q(f\circ\Phi_s)/\sqrt2+O(\varepsilon)$.

For the fast test use a circle coordinate $Y$ with $Y'=z_{\rm eff}/z$ where $1/z_{\rm eff}$ is the spatial mean of $1/z$. Since $b$ has mean zero,
$$Y=X+O(\varepsilon),\qquad z_{\rm eff}=-2c+O(\varepsilon^2)$$
with $Y(0)=0$. The source $-zla/\varepsilon$ and its first time derivative are bounded in all spatial smooth norms. Its mean in $Y$ contributes a constant. For the remaining part take a periodic primitive and integrate by parts along the translation of speed $z_{\rm eff}/\varepsilon$. This costs $O(\varepsilon)$ in every fixed smooth norm. Consequently the fast output modulo a constant is $q f(X-2cT)/\sqrt2+O(\varepsilon)$. The bounded constant has no limiting effect, since the ramp differs by $O(\varepsilon)$ from the uniform transports on bounded smooth families, and the initial zero modes vanish on the sea.

At the initial time, by Lemma \ref{edgesigned} and the change of variables to $a,b$ of Section \ref{gas}, the slow reading is therefore $Z_* R(f\circ\Phi_s)$ and the fast reading $Z_* L(f(\cdot-2c(T+1)))$ on the vacuum, up to vanishing norm. This gives the acoustic variance. For their differences from the microscopic vectors the fast translations in the 2 terms are identical and can be removed by a common unitary. On the right there is no such translation. Subtract the entries before squaring and apply Proposition \ref{defect}. This proves the last assertion as well.
\end{proof}

\section{Comparing microscopic and acoustic variances}

The second derivative in $h_p$ can change a variance. It can also change the vector substantially while preserving its limiting squared norm. We give both calculations. Write $u=s/m_*$.

\begin{samepage}
\begin{cor}\label{sine}
For $p=\eta\sin(2X)$, $\eta>0$, and $f=\cos X$, the 2 variances of Theorem \ref{critical} have the expansions
$$\begin{aligned}
 \mathcal V_{\rm mic}&=Z_*^2/2-\eta Z_*^2\sin u/4+O_s(\eta^2),\\
 \mathcal V_{\rm ac}&=Z_*^2/2-\eta Z_*^2 u/4+O_s(\eta^2).
\end{aligned}$$
Thus for each fixed $s>0$ the microscopic variance exceeds the acoustic variance for all sufficiently small positive $\eta$.
\end{cor}
\end{samepage}

\begin{proof}
At zero amplitude the right block of the cosine has only the entry from $-1/2$ to $1/2$, of value $1/2$. For the microscopic calculation before the gauge change the potential starts at second order. The phase is $-\eta\cos(2X)/2$. Put $B=e^{iuD_x^2/2}f e^{-iuD_x^2/2}$. The first variation of the gauged reading is $i[\cos(2X),B]/2$. In the stated entry the intermediate places are $-3/2,3/2$, giving $i(e^{iu}-e^{-iu})/8=-\sin u/4$. The expansion is valid in the block norm. Indeed the commutator of either smooth multiplier with $P_-$ is Hilbert-Schmidt. The Duhamel expansion in the bounded potential and the exponential of the phase converge also in the norm $\|B\|+\|[P_-,B]\|_{\rm HS}$ by the product rule and commutation of the free group with $P_-$. On the acoustic side
$$\cos\Phi_s=\cos X+\tfrac12\eta u(\cos3X-\cos X)+O_s(\eta^2)$$
in every smooth norm. The left variance stays equal to $Z_*^2/4$ in both calculations. Squaring gives the formulas.
\end{proof}

For the rubidium example $n=1$, $g=10$ we have $Z_*=1.18405931$, $m_*=1.36994029$. At $\eta=0.15$ the density modulation is $0.02826733\,\varepsilon\sin(2X)$. In \texttt{curvature.py} we diagonalize the one particle matrix at $|j|<32,64$ and compare with Fourier sums at $256,512$ points for
$$\cos\Phi_s(X)=\frac{\cos X}{(\cos^2 X+e^{4\eta u}\sin^2 X)^{1/2}}.$$
The changes on refinement are below $10^{-12}$. Centered 5 point derivatives with steps $0.001,0.0005$ agree with the 2 slopes within $2\cdot10^{-11}$. These computations concern the limiting equations.

Can one see this separation with a few dozen atoms? We compare the limits with a finite calculation for the same $p=\eta\sin(2X)$, $\eta=0.15$. With the polynomial switch of Section \ref{guide}, form the shallow profile by the periodic construction of Proposition \ref{prepare}. For each odd $N$ we take $\varepsilon=2\pi/N$ and boost by the mean final velocity.
$$\begin{array}{l|rrrr}
 &u=0&u=1&u=\pi/2&u=\pi\\[2pt]\hline\noalign{\vskip2pt}
 N=21&0.694154&0.656476&0.652006&0.705773\\
 N=41&0.697663&0.657980&0.652208&0.703954\\
 N=81&0.699359&0.658747&0.652249&0.702511\\[2pt]\hline\noalign{\vskip2pt}
 \text{Microscopic limit}&0.700998&0.659523&0.652268&0.700998\\
 \text{Acoustic limit}&0.700998&0.652444&0.628394&0.575664
\end{array}$$

The program \texttt{shallow.py} keeps the $434$ states of winding zero and degree $d_++d_-\le8$. It computes the Bethe energies and the signed density matrix elements at finite $N$, retaining harmonics $\pm2,\pm4$ of the potential. We use $240$ midpoint steps for the ramp and diagonalize the projected Hamiltonian for the hold. The cosine reading is projected to the same space. The signs are checked separately against wave functions of 3 particles in \texttt{signs.py}.

At $N=41$ lowering the cutoff to degree $6$ leaves $139$ states and changes the entries by about $10^{-6}$. In the degree $8$ calculation the weight of degrees $7,8$ at the sampled times is below $10^{-8}$ for all 3 particle numbers. This checks the occupation near the cutoff. It gives no bound on transitions to omitted states. At $u=\pi$ the result for $21$ atoms lies within $0.005$ of the microscopic limit and more than $0.13$ above the acoustic limit.

\enlargethispage{-5pt}
\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round,line join=round]
\definecolor{mic}{HTML}{0B5395}
\definecolor{ac}{HTML}{B26400}
\definecolor{first}{HTML}{B02758}
\definecolor{second}{HTML}{00826D}
\begin{scope}[xshift=0.00cm]
\node at (3.25,4.52) {Variance of the cosine reading};
\draw[black!15] (0,0.0000) -- (6.5,0.0000);
\node[left] at (0,0.0000) {$0.56$};
\draw[black!15] (0,1.0300) -- (6.5,1.0300);
\node[left] at (0,1.0300) {$0.60$};
\draw[black!15] (0,2.0600) -- (6.5,2.0600);
\node[left] at (0,2.0600) {$0.64$};
\draw[black!15] (0,3.0900) -- (6.5,3.0900);
\node[left] at (0,3.0900) {$0.68$};
\draw[black!15] (0,4.1200) -- (6.5,4.1200);
\node[left] at (0,4.1200) {$0.72$};
\draw[black!65] (0,4.12) -- (0,0) -- (6.5,0);
\draw (0.2500,0) -- +(0,-.055) node[below] {$0$};
\draw (2.1599,0) -- +(0,-.055) node[below] {$1$};
\draw (3.2500,0) -- +(0,-.055) node[below] {$\pi/2$};
\draw (6.2500,0) -- +(0,-.055) node[below] {$\pi$};
\node at (6.79,0) {$u$};
\draw[mic,line width=1.05pt] plot coordinates {
(0.2500,3.6307)
(0.3250,3.5777)
(0.4000,3.5251)
(0.4750,3.4730)
(0.5500,3.4214)
(0.6250,3.3705)
(0.7000,3.3202)
(0.7750,3.2707)
(0.8500,3.2221)
(0.9250,3.1744)
(1.0000,3.1276)
(1.0750,3.0818)
(1.1500,3.0371)
(1.2250,2.9936)
(1.3000,2.9512)
(1.3750,2.9100)
(1.4500,2.8702)
(1.5250,2.8316)
(1.6000,2.7944)
(1.6750,2.7585)
(1.7500,2.7241)
(1.8250,2.6912)
(1.9000,2.6597)
(1.9750,2.6298)
(2.0500,2.6014)
(2.1250,2.5746)
(2.2000,2.5494)
(2.2750,2.5259)
(2.3500,2.5039)
(2.4250,2.4837)
(2.5000,2.4652)
(2.5750,2.4483)
(2.6500,2.4332)
(2.7250,2.4198)
(2.8000,2.4082)
(2.8750,2.3984)
(2.9500,2.3903)
(3.0250,2.3840)
(3.1000,2.3795)
(3.1750,2.3768)
(3.2500,2.3759)
(3.3250,2.3768)
(3.4000,2.3795)
(3.4750,2.3840)
(3.5500,2.3903)
(3.6250,2.3984)
(3.7000,2.4082)
(3.7750,2.4198)
(3.8500,2.4332)
(3.9250,2.4483)
(4.0000,2.4651)
(4.0750,2.4837)
(4.1500,2.5039)
(4.2250,2.5259)
(4.3000,2.5494)
(4.3750,2.5746)
(4.4500,2.6014)
(4.5250,2.6298)
(4.6000,2.6597)
(4.6750,2.6912)
(4.7500,2.7241)
(4.8250,2.7585)
(4.9000,2.7944)
(4.9750,2.8316)
(5.0500,2.8702)
(5.1250,2.9100)
(5.2000,2.9512)
(5.2750,2.9936)
(5.3500,3.0371)
(5.4250,3.0818)
(5.5000,3.1276)
(5.5750,3.1744)
(5.6500,3.2221)
(5.7250,3.2707)
(5.8000,3.3202)
(5.8750,3.3705)
(5.9500,3.4214)
(6.0250,3.4730)
(6.1000,3.5251)
(6.1750,3.5777)
(6.2500,3.6307)
};
\draw[ac,dashed,line width=1.05pt] plot coordinates {
(0.2500,3.6307)
(0.3250,3.5777)
(0.4000,3.5250)
(0.4750,3.4726)
(0.5500,3.4206)
(0.6250,3.3688)
(0.7000,3.3174)
(0.7750,3.2663)
(0.8500,3.2155)
(0.9250,3.1650)
(1.0000,3.1149)
(1.0750,3.0650)
(1.1500,3.0155)
(1.2250,2.9663)
(1.3000,2.9175)
(1.3750,2.8689)
(1.4500,2.8207)
(1.5250,2.7728)
(1.6000,2.7253)
(1.6750,2.6780)
(1.7500,2.6311)
(1.8250,2.5845)
(1.9000,2.5382)
(1.9750,2.4923)
(2.0500,2.4467)
(2.1250,2.4014)
(2.2000,2.3564)
(2.2750,2.3118)
(2.3500,2.2675)
(2.4250,2.2235)
(2.5000,2.1798)
(2.5750,2.1365)
(2.6500,2.0935)
(2.7250,2.0508)
(2.8000,2.0084)
(2.8750,1.9664)
(2.9500,1.9247)
(3.0250,1.8833)
(3.1000,1.8423)
(3.1750,1.8015)
(3.2500,1.7611)
(3.3250,1.7211)
(3.4000,1.6813)
(3.4750,1.6419)
(3.5500,1.6028)
(3.6250,1.5640)
(3.7000,1.5255)
(3.7750,1.4874)
(3.8500,1.4495)
(3.9250,1.4120)
(4.0000,1.3749)
(4.0750,1.3380)
(4.1500,1.3014)
(4.2250,1.2652)
(4.3000,1.2293)
(4.3750,1.1937)
(4.4500,1.1584)
(4.5250,1.1234)
(4.6000,1.0888)
(4.6750,1.0544)
(4.7500,1.0204)
(4.8250,0.9867)
(4.9000,0.9533)
(4.9750,0.9202)
(5.0500,0.8874)
(5.1250,0.8549)
(5.2000,0.8227)
(5.2750,0.7908)
(5.3500,0.7592)
(5.4250,0.7279)
(5.5000,0.6969)
(5.5750,0.6663)
(5.6500,0.6359)
(5.7250,0.6058)
(5.8000,0.5760)
(5.8750,0.5465)
(5.9500,0.5173)
(6.0250,0.4884)
(6.1000,0.4597)
(6.1750,0.4314)
(6.2500,0.4034)
};
\draw[first,line width=0.85pt] (0.2500,3.4545) circle (2.65pt);
\draw[first,line width=0.85pt] (2.1599,2.4843) circle (2.65pt);
\draw[first,line width=0.85pt] (3.2500,2.3692) circle (2.65pt);
\draw[first,line width=0.85pt] (6.2500,3.7537) circle (2.65pt);
\draw[second,line width=0.85pt] (0.2500,3.5448) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (2.1599,2.5230) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (3.2500,2.3744) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (6.2500,3.7068) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\fill[black] (0.2500,3.5885) circle (1.05pt);
\fill[black] (2.1599,2.5427) circle (1.05pt);
\fill[black] (3.2500,2.3754) circle (1.05pt);
\fill[black] (6.2500,3.6697) circle (1.05pt);
\end{scope}
\begin{scope}[xshift=7.94cm]
\node at (3.25,4.52) {$10^3(\mathcal V_N-\mathcal V_{\rm mic})$};
\draw[black!15] (0,0.0000) -- (6.5,0.0000);
\node[left] at (0,0.0000) {$-8$};
\draw[black!15] (0,0.5886) -- (6.5,0.5886);
\node[left] at (0,0.5886) {$-6$};
\draw[black!15] (0,1.1771) -- (6.5,1.1771);
\node[left] at (0,1.1771) {$-4$};
\draw[black!15] (0,1.7657) -- (6.5,1.7657);
\node[left] at (0,1.7657) {$-2$};
\draw[black!43] (0,2.3543) -- (6.5,2.3543);
\node[left] at (0,2.3543) {$0$};
\draw[black!15] (0,2.9429) -- (6.5,2.9429);
\node[left] at (0,2.9429) {$2$};
\draw[black!15] (0,3.5314) -- (6.5,3.5314);
\node[left] at (0,3.5314) {$4$};
\draw[black!15] (0,4.1200) -- (6.5,4.1200);
\node[left] at (0,4.1200) {$6$};
\draw[black!65] (0,4.12) -- (0,0) -- (6.5,0);
\draw (0.2500,0) -- +(0,-.055) node[below] {$0$};
\draw (2.1599,0) -- +(0,-.055) node[below] {$1$};
\draw (3.2500,0) -- +(0,-.055) node[below] {$\pi/2$};
\draw (6.2500,0) -- +(0,-.055) node[below] {$\pi$};
\node at (6.79,0) {$u$};
\draw[first,line width=0.85pt] (0.2500,0.3401) circle (2.65pt);
\draw[first,line width=0.85pt] (2.1599,1.4577) circle (2.65pt);
\draw[first,line width=0.85pt] (3.2500,2.2772) circle (2.65pt);
\draw[first,line width=0.85pt] (6.2500,3.7596) circle (2.65pt);
\draw[second,line width=0.85pt] (0.2500,1.3728) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (2.1599,1.9003) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (3.2500,2.3366) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\draw[second,line width=0.85pt] (6.2500,3.2242) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\fill[black] (0.2500,1.8719) circle (1.05pt);
\fill[black] (2.1599,2.1260) circle (1.05pt);
\fill[black] (3.2500,2.3487) circle (1.05pt);
\fill[black] (6.2500,2.7996) circle (1.05pt);
\end{scope}
\draw[mic,line width=1.05pt] (.34,-.99) -- ++(.6,0) node[black,right] {Microscopic limit};
\draw[ac,dashed,line width=1.05pt] (4.11,-.99) -- ++(.6,0) node[black,right] {Acoustic limit};
\draw[first,line width=0.85pt] (7.7900,-0.9900) circle (2.65pt);
\node[right] at (7.8450,-.99) {$N=21$};
\draw[second,line width=0.85pt] (10.0000,-0.9900) ++(-1.5pt,-1.5pt) rectangle ++(3pt,3pt);
\node[right] at (10.0550,-.99) {$N=41$};
\fill[black] (12.2100,-0.9900) circle (1.05pt);
\node[right] at (12.2650,-.99) {$N=81$};
\end{tikzpicture}
\par\smallskip\small
Figure 1. The cosine variance for $p=0.15\sin(2X)$, $n=1$, $g=10$ and $u=s/m_*$. The symbols give the projected variances $\mathcal V_N$. The right panel shows their differences from the microscopic limit on a finer scale.
\end{minipage}
\end{center}

\subsection*{The narrow probe}

For the other reading let $\chi$ be real, smooth, supported inside $(-\pi,\pi)$ and one near zero. Periodize $f_d=\chi\varphi_d$. For a real number $t$ define $\gamma(t)$ to be $1/b$ if $t=a/b$ in lowest terms with $b>0$ odd, and zero otherwise. In particular $\gamma(0)=1$.

\begin{samepage}
\begin{thm}\label{narrow}
For every profile of Theorem \ref{critical}, at fixed $s$,
$$\mathcal V_{\rm mic}(s,f_d)=\frac{\pi n}{4c}+O_s(d^2),\qquad
 \mathcal V_{\rm ac}(s,f_d)=\frac{\pi n}{4c}+O_s(d^2).$$
In the same order of limits the squared norm of the integrated stress on the initial sea tends to
$$\frac{Z_*^2}2\left(1-\gamma\left(\frac{s}{2\pi m_*}\right)\right)$$
as $\varepsilon\downarrow0$ and then $d\downarrow0$. This limit is strictly positive unless $s$ is an integer multiple of $2\pi m_*$.
\end{thm}
\end{samepage}

\begin{proof}
Write $f_r$ for the circle coefficients of $f_d$. For $k\ge1$ and any $j\ge1$ we have
$$ f_{-k}=d e^{-kd}+O_j(d k^{-j}),\qquad
 f_k=O_j(d k^{-j}),\qquad |f_0|\le C d.$$
Indeed subtract the line transform of $\varphi_d$. Away from zero the $j$th derivative of the omitted tail has integral of its absolute value $O_j(d)$ for $j\ge1$. The mean follows by symmetry near zero and an absolute bound away from zero. Thus
$$\|P_+ f_d P_-\|_{\rm HS}=O(d),\qquad
 \sum_{k\ge1} k|f_{-k}|^2=d^2\sum_{k\ge1}k e^{-2kd}+O(d^2)=1/4+O(d^2).$$

We record why the first bound survives the slow evolution. Put $C_s=e^{-ish_p}P_-e^{ish_p}$. Then $S=C_s-P_-$ has a smooth kernel. Indeed $[h_p,P_-]$ has only crossing entries, bounded by a constant times $(1+|j|+|k|)|p_{j-k}|$ for opposite signs. Its entries decay faster than every power in both indices. The group preserves every Sobolev space with bounds on compact times, by the gauge formula and the bounded smooth potential in the resulting Schr\"odinger equation. Integrate the conjugated commutator, using these bounds on positive and negative Sobolev spaces. Exactly the same argument applies to the generator $(D_xp+pD_x)/(2m_*)$ of the transport with square root Jacobian. Its conjugation of multiplication gives $f_d\circ\Phi_s$ and the Sobolev bounds follow by change of variables.

In $(1-C_s) f_d C_s$ the extra terms are $P_+ f_d S$, $-S f_d P_-$ and $-S f_d S$. Each has Hilbert-Schmidt norm $O_s(d)$. For example the squared norm of column $j$ of $P_+ f_d$ is at most $C d^2(1+|j|)$ by the rapid bound on positive coefficients and the uniform $O(d)$ bound on the others. The rows of $f_d P_-$ obey the same estimate. Sum against the rapidly decreasing entries of $S$, using $|f_r|\le Cd$ for the term with 2 smooth factors. This proves both variance estimates and shows that the slow contribution to the squared difference tends to zero.

For a left move by $-k$, the initial index is $l+1/2$ with $0\le l<k$. The phase in the fast block of Theorem \ref{critical} is $\exp(iu k((k-1)/2-l))$. Consequently after division by $Z_*^2$ the squared difference is
$$2d^2\sum_{k\ge1}e^{-2kd}(k-{\rm Re}\,B_k)+o(1),\qquad
 B_k=\sum_{l=0}^{k-1} e^{iu k((k-1)/2-l)}.$$
Put $t=u/(2\pi)$. For irrational $t$ the contribution of $B_k$ tends to zero. Outside $\operatorname{dist}(kt,\mathbb Z)<\delta$ the geometric sum is bounded by $C/\delta$. Inside use $|B_k|\le k$ and equidistribution, giving upper limit $O(\delta)$ after weighting. Indeed the averages of every nonconstant Fourier character tend to zero by the geometric sum formula, and ordinary densities give the same proportions under weights $k e^{-2kd}$ by partial summation.

For $t=a/b$ in lowest terms the sums are bounded off the multiples of $b$. At $k=bl$ they equal $k(-1)^{al(bl-1)}$. If $b$ is odd this sign is always positive and the weighted fraction is $1/b$. If $b$ is even the signs alternate and the fraction is zero. This proves the asserted formula.
\end{proof}

There are 2 numerical checks in \texttt{split.py}. First take $n=1$, $g=10$ and solve the finite Bethe equations in the uniform gas, moving one of the last 2 numbers up by $2$. At boost $-c$ the frequencies in $u$ are $m_*(E-E_0-2\varepsilon c)/\varepsilon^2$, with $E$ the total rest energy. At $N=31$ they are $1.029289,-0.970802$ and at $N=511$ they are $1.001775,-0.998226$, approaching $1,-1$. Second, for the leading coefficients $d e^{-kd}$ at $d=0.001$ the fast squared differences divided by $Z_*^2$ at $t=1/2,1/3,\sqrt2$ are $0.500000,0.333333,0.499753$.

The sharp number is therefore compatible with a substantial error in the transported vector. At a generic time in this experiment the squared error tends to twice the sharp variance. The fast wave has kept its norm and lost its overlap with the transported reading. The narrow probe and the cosine distinguish 2 different effects of the same curvature of the energy levels.

\subsection*{Which profiles give the same variances?}

The choice of the second harmonic in the example has a reason. The first harmonic alone would hide the effect for every density reading. In fact one can recover all the higher harmonics from the initial discrepancy.

\begin{samepage}
\begin{thm}\label{classify}
In Theorem \ref{critical} the microscopic and acoustic variances agree for all real smooth tests and all sufficiently small $s>0$ if and only if $p_r=0$ for $|r|\ge2$. In that case both variances retain their initial values for all $s$.

More precisely let $B_u$ be the symmetric bilinear form obtained by polarizing $(\mathcal V_{\rm mic}-\mathcal V_{\rm ac})/Z_*^2$ on real tests at $s=m_*u$, then extending by complex bilinearity. For each integer $r\ge2$,
$$B_u(e^{-iX},e^{-i(r-1)X})=
 \frac{i r^2(r-1)^3}{24}p_r u^3+O_r(u^4)$$
as $u\downarrow0$ for the given smooth profile.
\end{thm}
\end{samepage}

\begin{proof}
Put $P=P_-$, $H=D_x^2/2$, $V=(D_xp+pD_x)/2$. The entry of $V$ from $j$ to $k$ is $(j+k)p_{k-j}/2$. If only the first harmonics and a constant are present, the only possible moves across zero have $j+k=0$. Thus $P$ commutes with both generators, proving the sufficiency.

For a real test $f$, twice the right contribution divided by $Z_*^2$ is the squared Hilbert-Schmidt norm of $[C_\theta(u),f]$, where
$$C_\theta(u)=e^{-iu(\theta H+V)}P e^{iu(\theta H+V)}$$
and $\theta=1,0$ for the microscopic and acoustic answers respectively. Indeed the 2 opposite blocks are adjoints. As in the proof of Theorem \ref{narrow}, $C_\theta-P$ has a smooth kernel. Its Taylor expansion in $u$ holds in every smooth kernel norm through any fixed order. All iterated commutators are smoothing from the first one on, and the integral remainder uses the same Sobolev bounds.

Complex conjugation sends $C_1$ to $1-C_{-1}$, so terms odd in $\theta$ cancel on real tests upon averaging the 2 signs. Every nonconstant Taylor term in $C_\theta$ contains at least one $V$ since $[H,P]=0$. Consequently the first possible change from $\theta=0$ is cubic and comes only from the linear variation of the variance at $P$ in direction
$$S=\frac i6[H,[H,[V,P]]].$$
The cubic coefficient after polarization on $f,h$ is therefore
$$ \operatorname{Tr}\left(S(fh-fPh-hPf)\right).$$
This follows by differentiating $-\tfrac12\operatorname{Tr}([C,f]^2)$ for real $f$ before complexification. Here $PS+SP=S$ because $S$ is off diagonal, and its smooth kernel makes each trace absolutely convergent.

Take $f=e^{-iX}$ and $h=e^{-i(r-1)X}$. Only the entries from $j-r$ to $j$ with $0<j<r$ of $S$ enter the trace. They are $i r^2(j-r/2)^3 p_r/6$. The return coefficient in the other factor is
$$1-{\bf1}_{j<r-1}-{\bf1}_{j<1}.$$
It is $-1$ at $1/2$, $1$ at $r-1/2$, and zero in between. The 2 end terms give the displayed coefficient. Equality on real tests forces all these coefficients to vanish, proving necessity by reality of $p$.
\end{proof}

The coefficient can be read from real density measurements. Write $c_k=\cos(kX)$, $s_k=\sin(kX)$ for the weights. By complex bilinearity the quantity on the left in Theorem \ref{classify} is
$$B_u(c_1,c_{r-1})-B_u(s_1,s_{r-1})-i\big(B_u(c_1,s_{r-1})+B_u(s_1,c_{r-1})\big).$$
For each pair one can use the variances of the sum and the difference of the weights on the same images. No measurement at 2 different times in the same gas is needed.

For example, at $r=2$ and $p=\eta\sin(2X)$ the coefficient is $\eta/12$. The mixed pair $e^{iX},e^{-iX}$ has zero cubic coefficient, since its return operator is diagonal. Thus the cosine variance difference starts with $Z_*^2\eta u^3/24$, in agreement with the expansion of $u-\sin u$. The calculation in \texttt{curvature.py} also checks both parts of the coefficient for a profile with several harmonics.

\subsection*{The fixed profile problem}

For a fixed transonic profile the ramp potential is of order one. In the generator of Section \ref{fields} it produces $X(V)/\varepsilon$. The evolution estimate then allows $\|(1+\mathcal{E})\psi\|$ of order $\varepsilon^{-2}$, far outside every fixed interval of excitation energies. Even the mean change in a macroscopic count can be of order $\varepsilon^{-1}$. A comparison about the initial uniform sea loses precisely the control needed to pass to the centered readings.

For the variance alone let $Y_\ell$ be the centered vector in Proposition \ref{defect} and $R_\ell$ the stress integrand on the initial state. If $Y_\ell$ is absolutely continuous with derivative $R_\ell$,
$$\|Y_\ell(t_1)\|^2-\|Y_\ell(t_0)\|^2
  =2\int_{t_0}^{t_1}{\rm Re}\langle R_\ell(t),Y_\ell(t)\rangle\,dt.$$
Assume the limiting stationary covariance satisfies the hypotheses of the sharp density theorem of \cite{VIII}. For $f=\chi\varphi_d$ it suffices that this mixed moment have upper limit at most zero in the order of Theorem \ref{main}. The initial term tends to the sharp value by Theorem \ref{uniform}, and \cite{VIII} gives this lower limit for the final term since $(1-\chi)\varphi_d\to0$ in $H^{1/2}$.

\begin{samepage}
\begin{question}
For a transonic profile independent of $\ell$ and sufficiently large fixed $g$, can one prove the integrated stress estimate of Proposition \ref{defect} during the smooth formation of the flow and every fixed hold? Does the large time covariance so obtained agree with that of the stationary scattering state with cold incoming data?
\end{question}
\end{samepage}

For a fixed profile our first variation already works with the centered pairing. Theorem \ref{narrow} shows why this distinction matters at finite coupling. Even a sharp variance would leave the passage from a frequency band to the prescribed real frequency in Question~12.4 of~\cite{VI}.

\phantomsection
\end{document}